\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Character depth in cyclic covers and a test for sliceness},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Geometric topology and knot concordance},
  pdfkeywords={knot concordance, cyclic branched covers, twisted Alexander polynomials, Alexander module, satellite knots, locally flat slice disks},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\La}{\Lambda}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\p}{\Phi_6}
\newcommand{\Is}{\mathrel{\doteq}}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\lk}{lk}

\title[Character depth in cyclic covers]{Character depth in cyclic covers and a test for sliceness}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}
\begin{document}

\begin{abstract}
For seventeen explicit knot diagrams, every finite character factoring through the integral image in the semisimple rational Alexander quotient gives a twisted Alexander norm in every cyclic degree. This includes every finite reduction of an integral class on a cyclic branched cover. For each of the primes five and seven, a character of that order from the second Alexander layer on the corresponding thirty- or forty-two-fold cover fails the norm test throughout the prime-power tower. This excludes locally flat slice disks in integral homology four-balls. The separation persists under every zero-framed satellite pattern of positive winding taking the unknot to the unknot. We prove a longest-block inclusion and a fixed prime-power coefficient test with a finite stopping bound. We also give direct certificates for 730 previously obstructed census diagrams and explain why restriction at degree six need not have half dimension.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Can every character visible to integral cohomology miss an obstruction to a slice disk? We give examples where this happens simultaneously in all cyclic degrees. The additional characters that detect the obstruction come from a thicker quotient of the same Alexander module.

The classical approach goes back to Casson and Gordon~\cite{CG1978,CG1986} and Gilmer~\cite{Gilmer1983}. For twisted Alexander versions see Kirk and Livingston~\cite[Theorem~6.2]{KirkLivingston1999} and Herald, Kirk, and Livingston~\cite[Theorem~8.1]{HKL2010} with their respective prime restrictions. If $d$ is a prime power, $|\Delta_K(1)|=1$ prevents $\Delta_K$ from vanishing at a nontrivial $d$th root of unity. Thus the cyclic branched cover $\Sigma_d K$ is a rational homology sphere. For a slice knot the disk supplies a metabolizer for its finite linking form.

This finiteness can fail at composite degrees. At $d = 6$, the sixth cyclotomic polynomial $\p(t) = t^2 - t + 1$ satisfies $\p(1) = 1$ and can divide $\Delta_K(t)$ to arbitrary even multiplicity, so $H_1(\Sigma_6 K;\Z)$ can have positive free rank while the rational Alexander module $A_{\Q}(K) = H_1(X_\infty;\Q)$ carries nontrivial higher primary layers $\La / (\p^e)$ ($e \ge 2$) invisible on $\Sigma_6 K$ itself. Two features matter here.
\begin{enumerate}
\item[(i)] Under the annihilation hypothesis of Lemma~\ref{lem:integral-depth-one}, reductions of integral cover classes factor through $L_1(P)=\im(A\to A_{\Q}/P A_{\Q})$. In our examples $A_{\Q}\cong\La/(P^4)$, and $L_2(P)=\im(A\to A_{\Q}/P^2 A_{\Q})$ supplies further characters at composite degrees. The integral images are essential since a rational vector space has no nonzero homomorphism to a finite additive group.
\item[(ii)] Restriction from the sixfold branched cover of a slice disk has isotropic image for the form~\eqref{eq:omega-def}. Its dimension need not be half the boundary dimension. The image can be the entire space, as the ribbon disk of Proposition~\ref{prop:k8n1-counterexample} shows. The algebraic inclusion of Remark~\ref{rem:degree-six-defect} illustrates a different defect without asserting its geometric realization.
\end{enumerate}

The purpose of this article is twofold. First, we establish an all-degree separation between the first two layers of the Alexander module across seventeen explicit diagrams of $23$ to $26$ crossings (printed in full in Appendix~\ref{app:seeds}) and prove that this all-degree separation persists under every zero-framed satellite pattern of positive winding $m \ge 1$ taking the unknot to the unknot (Theorem~\ref{thm:main} and Corollary~\ref{cor:cables}). Second, replacing the false half-dimensional degree-six image assumption by infinite-cover primary-length duality, cup-product isotropy on saturated Eisenstein lines, and prime-power unbranched tower lifting, we prove a general longest-block inclusion criterion (Proposition~\ref{prop:gap}), a fixed prime-power coefficient alternative valid at every prime including $q = 2$ together with an explicit finite stopping rule for eventual normhood (Proposition~\ref{prop:finite} and Lemma~\ref{lem:stop}), and uniform direct certificates excluding locally flat slice disks in integral homology four-balls for $730$ Dunfield--Gong Version~1 census diagrams (Theorem~\ref{thm:census}).

\subsection{Conventions, cyclic covers, and character depth}\label{subsec:conventions}

All manifolds are Hausdorff, second countable, and oriented unless noted otherwise. Write $S^3 = \partial B^4$ with outward-normal-first boundary orientation.

\begin{definition}\label{def:conventions}
Let $K \subset S^3$ be an oriented knot with exterior $X = X_K = S^3 \setminus \operatorname{int}(\nu(K))$, positive meridian $\mu = \mu_K$ ($\lk_{S^3}(\mu, K) = +1$), preferred zero-framed longitude $\lambda = \lambda_K \subset \partial X$ ($\lk_{S^3}(\lambda, K) = 0$), and zero-framed Dehn surgery $M = M_K = S^3_0(K)$.
\begin{enumerate}
\item[(1)] \emph{Ambient four-manifolds.} An \emph{integral homology four-ball} is a compact connected oriented topological four-manifold $B$ with $\partial B = S^3$ and $H_*(B;\Z) \cong H_*(\mathrm{pt};\Z)$. A \emph{slice disk} for $K$ in $B$ means a compact connected properly embedded locally flat disk $D \subset B$ with $\partial D = K$. More generally, an \emph{integral homology circle filling} of $M$ is a compact connected oriented topological four-manifold $W$ with $\partial W = M$ and $H_*(W;\Z) \cong H_*(S^1;\Z)$ such that $H_1(W;\Z)$ is generated by the image of $\mu$. By topological normal-bundle existence~\cite[Theorem~5.16 and Proposition~15.3]{FNOP2025} and excision, the exterior $W = B \setminus \operatorname{int}(\nu(D))$ of any locally flat slice disk $D \subset B$ in an integral homology four-ball is an integral homology circle filling of $M$.
\item[(2)] \emph{Cyclic covers and Alexander modules.} Let $h \colon \pi_1(X) \twoheadrightarrow \Z$ send $\mu \mapsto 1$, extending to $\pi_1(M) \twoheadrightarrow \Z$. For $d \ge 1$, denote by $X_d \to X$ and $M_d \to M$ the connected $d$-fold unbranched cyclic covers corresponding to $h^{-1}(d\Z)$, by $\Sigma_d K$ the $d$-fold cyclic cover of $S^3$ branched along $K$, and by $X_\infty, M_\infty$ (and $W_\infty$ for a filling $W$) the connected infinite cyclic covers corresponding to $\ker(h)$, with height-one deck generator $t$ corresponding to $\mu$. Write
\begin{equation}\label{eq:alex-defs}
  A_Y = H_1(Y_\infty;\Z), \qquad A = A_X = A_M, \qquad
  A_{\Q} = A \otimes_{\Z} \Q, \qquad \La = \Q[t^{\pm 1}],
\end{equation}
and set $p(t) = \p(t) = t^2 - t + 1$. Because a Seifert surface $F \subset X$ bounded by $\lambda$ has trivial normal bundle in $S^3$, pushing loops on $F$ off $F$ shows $\pi_1(F) \subseteq \ker(h)$; hence each lift of $\lambda$ bounds a lifted Seifert surface in $X_\infty$, identifying $A_X = A_M$. Splitting the covering exact sequence by $\mu^d$ and filling the lifted meridian to form $\Sigma_d K$ yield canonical decompositions
\begin{equation}\label{eq:cover-split}
  H_1(X_d;\Z) = \Z\langle \mu^d \rangle \oplus A / (t^d - 1)A = H_1(M_d;\Z),
  \qquad H_1(\Sigma_d K;\Z) = A / (t^d - 1)A,
\end{equation}
compatible under covering projections $X_{md} \to X_d$ and $M_{md} \to M_d$. The deck variable $t$ acts on linear functionals $\varphi$ on $A_Y$ by precomposition, $(t\varphi)(a) = \varphi(ta)$.
\item[(3)] \emph{Relative twisted Alexander polynomials and norms.} Let $\chi \colon A / (t^d - 1)A \to R_0$ be a finite additive character into a cyclic group, viewed multiplicatively as a homomorphism into the roots of unity of its \emph{character field} $E = \Q(\im \chi) \subset \C$ and extended to $H_1(X_d;\Z)$ in~\eqref{eq:cover-split} by $\chi(\mu^d) = 1$. Equip $E[s^{\pm 1}]$ with the rank-one unitary representation of $\pi_1(X_d)$ sending a loop $\gamma$ of $h$-height $d m$ to $\chi(\gamma \mu^{-dm}) s^m$. Define $f_{K,d,\chi}(s) \in E[s^{\pm 1}]$ to be the order $\ord_{E[s^{\pm 1}]} H_1(X_d, \widetilde{\mu}; E[s^{\pm 1}]_\chi)$ of the first homology relative to the full lifted meridian circle $\widetilde{\mu} \subset X_d$ (setting $f_{K,d,\chi} = 0$ if the module is not $E[s^{\pm 1}]$-torsion). For $f, g \in E[s^{\pm 1}]$, write $f \Is g$ if $f = c s^k g$ for some $c \in E^\times$ and $k \in \Z$. Write $g^\dagger(s) = \overline{g}(s^{-1})$, conjugating coefficients in $E \subset \C$ and inverting $s$. A polynomial $f \in E[s^{\pm 1}]$ is a \emph{norm over $E$} if $f \Is g g^\dagger$ for some nonzero $g \in E[s^{\pm 1}]$. When $\chi = 0$ ($E = \Q$), restriction of scalars along $s = t^d$ identifies $f_{K,d,0}(s)$ with $\Delta_K^{[d]}(s)$, the ordinary Alexander polynomial with all roots raised to the $d$th power retaining multiplicities.
\item[(4)] \emph{Alexander layers and character depth.} Let $P \in \Z[t]$ be a squarefree monic polynomial with unit constant term $P(0) = \pm 1$ such that $P^e A_{\Q} = 0$ for some $e \ge 1$ (in Theorem~\ref{thm:main}, $e = 4$). For each integer $i \ge 1$, define the \emph{$i$th Alexander layer} of $A$ relative to $P$ to be the $\Z[t^{\pm 1}]$-quotient, torsion-free as an abelian group,
\begin{equation}\label{eq:layer-def}
  L_i(P) = \im\bigl(A \longrightarrow A_{\Q} / P^i A_{\Q}\bigr).
\end{equation}
A finite character $\chi$ of $H_1(\Sigma_d K;\Z) = A / (t^d - 1)A$ has \emph{depth at most $i$} (with respect to $P$) if its pullback to $A$ factors through $L_i(P)$, and has \emph{depth two} if it has depth at most two and not depth at most one.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:integral-depth-one}
Let $P \in \Z[t]$ be monic with $P(0)=\pm 1$ and squarefree over $\Q$ with $P^e A_{\Q} = 0$ for some $e \ge 1$. For every $d \ge 1$ and every integral homomorphism $\varphi \in \Hom_{\Z}(H_1(\Sigma_d K;\Z), \Z)$, every finite reduction $\chi = \varphi \bmod m$ ($m \ge 1$) has depth at most one with respect to $P$.
\end{lemma}

\begin{proof}
Pull $\varphi$ back to $A \to \Z$ and extend scalars to $\varphi_{\Q} \colon A_{\Q} \to \Q$. Since $\varphi$ factors through $A / (t^d - 1)A$, $\varphi_{\Q}$ vanishes on $(t^d - 1)A_{\Q}$. Because $P^e A_{\Q} = 0$, $A_{\Q} = \bigoplus_{Q \mid P} A_{\Q,Q}$ decomposes over the irreducible divisors $Q \in \Q[t]$ of $P$. In characteristic zero $t^d - 1$ is separable: if $Q \mid t^d - 1$, then $Q$ divides $t^d - 1$ to multiplicity one because $t^d - 1$ is squarefree, so $(t^d - 1)A_{\Q,Q} = Q A_{\Q,Q}$; if $Q \nmid t^d - 1$, then $\gcd(Q, t^d - 1) = 1$, so multiplication by $t^d - 1$ is an automorphism of $A_{\Q,Q}$ and $(t^d - 1)A_{\Q,Q} = A_{\Q,Q} \supseteq Q A_{\Q,Q}$. Since $P$ is squarefree, $P A_{\Q} = \bigoplus_{Q \mid P} Q A_{\Q,Q} \subseteq (t^d - 1)A_{\Q} \subseteq \ker(\varphi_{\Q})$. Thus $\varphi \colon A \to \Z$ vanishes on $\ker(A \to A_{\Q} / P A_{\Q})$ and factors through $L_1(P)$, and so does its reduction modulo $m$.
\end{proof}

Lemma~\ref{lem:integral-depth-one} does not assert the converse: a character on the layer need not lift to an integral homomorphism $H_1(\Sigma_d K;\Z) \to \Z$. Theorem~\ref{thm:main}(1) below proves normhood for \emph{all} depth-one characters in every degree $d \ge 1$, hence in particular for all reductions of integral classes on $\Sigma_d K$.

\subsection{Main results}\label{subsec:results}

Our first theorem separates the first two layers of the Alexander module across all cyclic degrees and all positive-winding zero-framed satellites with unknotted companion image.

\begin{theorem}\label{thm:main}
Let $J$ be any of the seventeen knot diagrams listed in Table~\ref{tab:seeds} and printed in Appendix~\ref{app:seeds}. Let $C \subset S^1 \times D^2$ be any oriented knot pattern of winding number $m \ge 1$ whose unknot satellite $C(U)$ is isotopic to the unknot $U$, form the zero-framed satellite $K = C(J) \subset S^3$, and set $P(t) = \p(t^m) = t^{2m} - t^m + 1$.
\begin{enumerate}
\item[(1)] The rational Alexander module satisfies $A_{\Q}(K) \cong \La / (P^4)$. For every cyclic covering degree $d \ge 1$ and every finite character $\chi$ of $H_1(\Sigma_d K;\Z)$ of depth at most one with respect to $P$, the twisted polynomial $f_{K,d,\chi}(s)$ is a norm over its character field. In particular, every finite reduction of an integral cohomology class on $\Sigma_d K$ produces a norm for every $d \ge 1$.
\item[(2)] For each prime $q \in \{5, 7\}$, there exists a character $\chi$ of order $q$ and depth two on $H_1(\Sigma_{6qm} K;\Z)$ such that for every integer $r \ge 0$ and every $k \ge 1$, the powered polynomial $f_{K,6qm,\chi}^{[q^r]}$ fails to be a norm over $\Q(\zeta_{q^k})$. Consequently, $M_K$ admits no integral homology circle filling with meridian generating $H_1$, and $K$ bounds no locally flat slice disk in any compact oriented integral homology four-ball with boundary $S^3$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:cables}
For each diagram $J$ in Table~\ref{tab:seeds} and every integer $m \ge 1$, the $(m,1)$-cable $J_{m,1}$ satisfies Conclusions~\textup{(1)} and~\textup{(2)} of Theorem~\ref{thm:main}, and the family $\{J_{m,1}\}_{m \ge 1}$ represents infinitely many pairwise non-isotopic knot types distinguished by the Laurent widths $8m$ of their Alexander polynomials $\Delta_{J_{m,1}}(t) \Is \p(t^m)^4$.
\end{corollary}

\begin{remark}\label{rem:main-scope}
Theorem~\ref{thm:main}(1) deliberately restricts to characters of depth at most one, whereas Theorem~\ref{thm:main}(2) draws its obstructing characters from $L_2(P)$. We make no claim that $K$ passes all metabelian tests (indeed Theorem~\ref{thm:main}(2) is a metabelian obstruction excluding topological sliceness), that the seventeen seeds or their satellites generate linearly independent subgroups in concordance, or that any seed furnishes a counterexample to the Slice--Ribbon Conjecture. Moreover, Theorem~\ref{thm:main} treats the seventeen diagrams literally via their planar-diagram arrays in Appendix~\ref{app:seeds}; the normalized Kauffman bracket pairs in Table~\ref{tab:seeds} show that the seventeen diagrams are pairwise distinct up to mirror and distinct from the $730$ selected census diagrams below, without assuming minimal crossing numbers or certifying the fusion histories annotated in the originating search catalogue.
\end{remark}

Our second main theorem applies the corrected infinite-cover degree-six criterion to three disjoint cohorts of planar diagrams from the Dunfield--Gong Version~1 archive~\cite{DunfieldGongData2025}: the baseline $720$-knot cohort \id{old720}, the five-knot rank-four expansion \id{add5} (giving the $725$-ID subtotal), and five further rank-four diagrams \id{other5} whose degree-six cup pairing vanishes identically.

\begin{theorem}\label{thm:census}
None of the $730$ Dunfield--Gong Version~1 census knots in the disjoint cohorts \id{old720} ($720$~IDs), \id{add5} ($5$~IDs), and \id{other5} ($5$~IDs) listed by record number in Appendix~\ref{app:ids} and summarized in Table~\ref{tab:counts} bounds a locally flat slice disk in any compact oriented integral homology four-ball with boundary $S^3$, nor does the zero surgery of any of the $730$ knots admit an integral homology circle filling with meridian generating first homology. Across these $730$ census diagrams, $458$ have $b_1(\Sigma_6 K) = 2$, $259$ have $b_1(\Sigma_6 K) = 4$, and $13$ have $b_1(\Sigma_6 K) = 6$.
\end{theorem}

Beyond Theorems~\ref{thm:main} and~\ref{thm:census}, Sections~\ref{sec:tower} and~\ref{sec:six} record three general structural tools for composite cyclic covers of integral homology circle fillings:
\begin{itemize}
\item \emph{Longest-block inclusion} (Proposition~\ref{prop:gap}): whenever the longest $\p$-primary block of $D = H^1(M_\infty;\Q)_{\p}$ has length $e$ strictly exceeding the next block length $b \ge 0$, the infinite-cover restriction subspace $L \subseteq D$ contains $\p^{\,e - \lceil (e-b)/2 \rceil} D$, and in particular contains the entire last nonzero layer $\p^{e-1} D$.
\item \emph{Fixed prime-power coefficients including $q = 2$} (Proposition~\ref{prop:finite}): for every prime $q$ (including $q = 2$), every $k \ge 1$, and every cyclic degree $d \ge 1$, $\Hom_{\Z}(A / (t^d - 1)A, \Z / q^k \Z)$ contains a deck-invariant subgroup $B_{d,k}$ of at least square-root order on which every nonzero character yields an eventual norm over $\Q(\zeta_{q^k})$ along the $q$-power tower, including torsion characters that do not lift integrally.
\item \emph{Finite eventual-norm stopping bound} (Lemma~\ref{lem:stop}): for any nonzero Laurent polynomial $f \in \Q(\zeta_{q^k})[s^{\pm 1}]$ of width $h$, eventual normhood of $f^{[q^r]}$ over $\Q(\zeta_{q^k})$ is decided at the first exponent $r \ge 0$ satisfying $q^r(q - 1) > [\Q(\zeta_{q^k}) : \Q]\max(1, h)^2$.
\end{itemize}

\subsection{Relation to prior work and scope boundaries}\label{subsec:prior}

We separate the individual four-ball exclusions in Theorem~\ref{thm:census} from prior preprints and from concordance-group classification questions treated elsewhere:
\begin{itemize}
\item \emph{Precedence on the $730$ census diagrams.} None of the $730$ individual census non-sliceness statuses in Theorem~\ref{thm:census} should be regarded as a newly announced four-ball status. Brejevs~\cite[Theorem~1, Proposition~2 and Lemmas~6--8]{Brejevs2026} formulated a stable twisted Alexander obstruction for arbitrary cyclic degrees and prime-order characters whose proof in~\cite[\S2]{Brejevs2026} already permits integral homology four-balls; his exclusion table at commit \texttt{55f2b32f} covers $718/720$, $723/725$, and $728/730$ of our census IDs ($697$ at $(N,p) = (6,5)$, $17$ at $(6,7)$, $1$ at $(6,13)$, and $13$ solely via concordance reduction to \id{K14n3713}, which here receive direct radical certificates). Tark~\cite[Lemma~407, Corollary~408 and Theorem~409, pp.~905--908]{Tark2026} excluded locally flat standard-ball slice disks (and determined four-ball genus one) for the remaining two rank-four diagrams \id{18nh_00706780} and \id{18nh_00942727} inside \id{old720} using order-five characters on $\Sigma_6$, $\F_{25}$-Blanchfield isotropy, and prime-tower root parity. Twenty-four of the $720$ baseline rows also coincide with the homotopy-ribbon exclusions of Dunfield and Gong~\cite[Table~8]{DunfieldGong2025}. Theorem~\ref{thm:census} provides a uniform, independently replayed certificate set across all $730$ diagrams (including the integral homology circle formulation for \id{18nh_00706780} and \id{18nh_00942727} and direct radical witnesses on the thirteen target-only rows), without claiming priority over~\cite{Brejevs2026,Tark2026}.
\item \emph{Relation to the public twelve-knot certificate release.} The public release~\cite[package 02, nonslice proof and satellite argument, \S\S2--5, 9]{MemarzanjanyCerts2026} already employed rational primary image projections, increased prime-power character orders, higher primary modules, and satellite formulas on twelve census knots and their cables. The $730$ census IDs here are disjoint from those twelve subjects, the $194$ nondouble-slice subjects, the seven determinant-one examples and the twelve ribbon subjects~\cite[packages 02 and 03, cohort lists]{MemarzanjanyCerts2026}. Seven of the $730$ occur in the reference atlas~\cite[package 01, \id{reference/atlas.tsv}]{MemarzanjanyCerts2026}. Six have a smooth obstruction flag there. The seventh, \id{K15n157903}, does not. Our principal mathematical contribution here is the joint \emph{all-degree} normhood on $L_1(P)$ paired with uniform $L_2(P)$ failure across all positive-winding unknot-preserving satellites in Theorem~\ref{thm:main}, together with the longest-block bound, the fixed-coefficient theorem and stopping rule, and the explicit analysis of the degree-six restriction defect.
\item \emph{Scope.} We give single-knot exclusions. We do not address independence of signed sums, concordance order, or four-ball genus beyond nonsliceness. Brejevs's Proposition~11 and \S3.5 already give a finite collision bound over the prime character field. Lemma~\ref{lem:stop} allows the higher fields $\Q(\zeta_{q^k})$ and an input without reciprocal symmetry. Tark's Lemma~407 and Corollary~408 already use marked primitive isotropic lines at inert and split primes for a split rational module. Our argument uses the integral cup form and also treats nonsplit primary blocks.
\item \emph{Open inputs and limits.} We make no claim concerning slice disks in rational homology four-balls, immersed disks, or the Slice--Ribbon Conjecture. Topological four-manifold inputs---existence of normal bundles for locally flat disks, finite CW homotopy type, and twisted Poincar\'e--Lefschetz duality---are invoked explicitly from Friedl, Nagel, Orson, and Powell~\cite{FNOP2025}.
\end{itemize}

\section{Methodology}\label{sec:methods}

The proofs use duality on the infinite cover, exact lattice calculations and polynomial identities. We describe how we obtained and tested them.

\subsection{Human and AI contributions}\label{subsec:roles}

Fereydoun Memarzanjany directed the research and set the verification and editorial goals.

The project records identify the following AI contributions.
\begin{itemize}
\item Google Gemini~4 Neon carried out the initial sixfold searches, identified the first five additions and generated the catalogue from which the seventeen diagrams were selected.
\item Anthropic Claude Opus~5.5 checked the cyclic cases, including the characteristic-zero calculation on \id{K15n157903}, and worked on census comparisons. Anthropic Claude Fable~5.2 generated the rank-four, radical and original depth-two certificate streams.
\item OpenAI GPT-6.3 Astra contributed the cyclic obstruction and \id{K15n157903} example, the restriction defect and ribbon example, cup calculations, the coefficient and stopping arguments, symbolic identities, three additional order-five witnesses, the all-degree satellite argument, literature comparisons, replay code and an earlier draft.
\item Google Gemini~4 Carbon drafted the preceding expanded manuscript, including its appendix, and ran computational checks. OpenAI GPT-6.3 Astra at maximum reasoning effort via Codex reviewed that draft, checked computations and references and supplied corrections, the census index and further checks. A separate review with the same model checked that revision and corrected a sign, an eigenspace description and source references.
\end{itemize}
AI tools are not authors.

\subsection{Data access, reproducibility, and limits of formalization}\label{subsec:limits}

The $730$ census planar diagrams in Theorem~\ref{thm:census} come verbatim from the CC0 Version~1 dataset of Dunfield and Gong~\cite{DunfieldGongData2025} (\id{data/plausibly_unknown.csv}). To ensure that Theorem~\ref{thm:main}, Proposition~\ref{prop:k8n1-counterexample}, and Proposition~\ref{prop:k15-char0} are completely defined and checkable from the printed text alone without reliance on any private archive, Appendix~\ref{app:seeds} prints the literal planar-diagram arrays for all seventeen seeds of Table~\ref{tab:seeds} together with explicit integral depth-two cocycle vectors $u^{(5)}, u^{(7)} \in \Z^{4(n-1)}$ and the planar-diagram arrays for \id{K8n1} and \id{K15n157903}.

All computations reported in Sections~\ref{sec:satellites} and~\ref{sec:checks} use exact integer, rational, finite-field ($\F_5$, $\F_7$, $\F_{\ell^2}$, $\F_{1000003}$), and multivariate integer Laurent polynomial arithmetic ($\Z[x^{\pm1},y^{\pm1},s^{\pm1}]$); no floating-point approximation or probabilistic primality/rank heuristic enters any certificate. In our verification environment (Ubuntu Linux under WSL with core dumps disabled, Python~3.12.3, GNU \texttt{g++}~13.3.0, and \texttt{python-flint}~0.9.0), all $4{,}510$ finite-field witness assignments (including repeated inputs) were checked by two C++17 implementations (sheet-by-sheet Schur elimination with Newton interpolation versus full $d(n-1) \times d(n-1)$ Gaussian elimination with Lagrange interpolation), all rank-four isotropic lines and rank-six radical spaces were checked by two cup-product and line-enumeration implementations, and all seventeen three-variable torus identities~\eqref{eq:univ} together with the $68$ lower-period specializations~\eqref{eq:two}--\eqref{eq:three} and the \id{K15n157903} polynomial were verified by exact fraction-free Laurent elimination. The implementations share the mathematical formulas and some input processing. Section~\ref{subsec:repro} specifies a finite search that uses the printed data and the public census. No public code deposit is asserted.

\emph{Formal verification.} No theorem here is certified by a Lean package for this paper. A related private Lean~4.34.1 proof in \texttt{Frontier.SliceAndBraid.Proofs}, named \texttt{compositeCover\_\allowbreak integralDual\_\allowbreak and\_\allowbreak rank6Kernel}, treats pullback of integral duals under a surjection, including bijectivity for torsion kernel, and containment of the kernel of a rank-two Hermitian form in any totally isotropic subspace of dimension at least two in dimension three. The latter is a comparison, not a formal proof of the radical argument below. The topology, character extensions, satellite argument and diagram computations here remain outside that result.

\section{Extension, duality, and finite stopping along cyclic towers}\label{sec:tower}

Throughout Sections~\ref{sec:tower} and~\ref{sec:six}, let $K \subset S^3$ be an oriented knot with exterior $X$, positive meridian $\mu$, and zero surgery $M = S^3_0(K)$, and assume that $M = \partial W$ where $W$ is a compact connected oriented four-dimensional integral homology circle generated in $H_1(W;\Z) \cong \Z$ by $\mu$ (Definition~\ref{def:conventions}(1)). By~\cite[Theorem~3.16 and Appendix~A]{FNOP2025}, $(W, M)$ has the homotopy type of a finite CW pair (use finite models of both spaces and the mapping cylinder of a cellular approximation to inclusion, using the boundary collar) and satisfies Poincar\'e--Lefschetz duality with arbitrary local coefficients.

\subsection{Topological acyclicity and boundary-image duality}\label{subsec:boundary-image}

For a space $Z$ with a specified height map, the notation $H_*(Z_\infty;F(t))$ below means homology of $C_*(Z_\infty;F)\otimes_{F[t^{\pm1}]}F(t)$, and likewise for pairs. Equivalently we use coefficients on the base with monodromy $t^{h(\gamma)}$. We use the same convention for Laurent coefficients on the base. For the background on linking and torsion duality see Blanchfield~\cite[pp.~340--342]{Blanchfield1957}, Kirk and Livingston~\cite[\S3]{KirkLivingston1999} and Brejevs~\cite[Lemma~6]{Brejevs2026}.

\begin{lemma}\label{lem:duality-exact}
Let $F$ be either $\Q$ or $\F_q$ ($q$ prime).
\begin{enumerate}
\item[(1)] The infinite cyclic covers $W_\infty$ and $M_\infty$ satisfy $H_*(W_\infty; F(t)) = 0$ and $H_*(M_\infty; F(t)) = 0$, and $H_j(W_\infty; F)$ and $H_j(M_\infty; F)$ are finite-dimensional over $F$ for every $j \ge 0$.
\item[(2)] More generally, let $(V, Y)$ be a compact connected oriented topological four-manifold with connected boundary $Y = \partial V$, and let $B = E[s^{\pm 1}]$ be a Laurent polynomial ring over a field $E$ with involution $a \mapsto \bar{a}$ extended to $B$ by $s^\dagger = s^{-1}$. Let $B_\rho$ be a unitary rank-one local system on $V$ such that $H_*(V; \Frac(B)_\rho) = 0$ and $H_*(V; \Frac(B)_{\bar{\rho}}) = 0$. Then $H_*(Y; \Frac(B)_\rho) = 0$, and with $I = \im\bigl(H_1(Y; B_\rho) \to H_1(V; B_\rho)\bigr)$ there is a short exact sequence of finitely generated torsion $B$-modules
\begin{equation}\label{eq:exact}
  0 \longrightarrow \overline{\Ext^1_B(I, B)} \longrightarrow H_1(Y; B_\rho) \longrightarrow I \longrightarrow 0.
\end{equation}
In particular, $\ord_B H_1(Y; B_\rho) \Is (\ord_B I)(\ord_B I)^\dagger$ is a norm over $E$, and at every self-reciprocal irreducible $\pi \Is \pi^\dagger$ of $B$, both $I$ and $\ker\bigl(H_1(Y; B_\rho) \to H_1(V; B_\rho)\bigr)$ have primary $\pi$-length equal to half that of $H_1(Y; B_\rho)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), since $(W, \mu)$ is an integral homology equivalence, universal coefficients give $H_*(W, \mu; F) = 0$. Specializing the finite free $F[t^{\pm 1}]$-chain complex $C_*(W_\infty, \widetilde{\mu}_\infty; F)$ at $t = 1$ recovers the acyclic complex $C_*(W, \mu; F)$; by semicontinuity of matrix ranks from $t = 1$ to the generic point $F(t)$, $H_*(W_\infty, \widetilde{\mu}_\infty; F(t)) = 0$. Because $C_*(\widetilde{\mu}_\infty; F(t))$ is $F(t) \xrightarrow{t - 1} F(t)$ with $t - 1 \neq 0$, $H_*(\widetilde{\mu}_\infty; F(t)) = 0$ and hence $H_*(W_\infty; F(t)) = 0$. By~(2) applied to $(W, M)$ over $B = F[t^{\pm 1}]$ with $\rho(\gamma)=t^{h(\gamma)}$ (inverting $t$ gives the conjugate acyclicity), $H_*(M_\infty; F(t)) = 0$ as well. Every $H_j(W_\infty; F)$ and $H_j(M_\infty; F)$ is therefore a finitely generated torsion module over the PID $F[t^{\pm 1}]$, hence finite-dimensional over $F$.

For~(2), write $C_\rho(Z)$ for the twisted chain complex and $C_\rho^\vee(Z)=\overline{\Hom_B(C_\rho(Z),B)}$ for its conjugate dual cochain complex. Unitarity identifies the dual local coefficients after conjugation with the original ones. Over $\mathcal K=\Frac(B)$, twisted Poincar\'e--Lefschetz duality~\cite[Theorem~A.15]{FNOP2025} identifies relative homology in degree $j$ with the conjugate dual of absolute homology in degree $4-j$, hence with zero. By exactness all boundary homology over $\mathcal K$ vanishes too. Consequently all three Laurent homologies are finitely generated torsion modules.

Over the PID $B$, naturality of Poincar\'e--Lefschetz duality on $(V, Y)$ and Poincar\'e duality on the closed three-manifold $Y$ identifies the connecting homomorphism $\partial \colon H_2(V, Y; B_\rho) \to H_1(Y; B_\rho)$, up to sign, with the cohomology restriction $i^*\colon H^2(C_\rho^\vee(V))\to H^2(C_\rho^\vee(Y))$. For $Z \in \{V, Y\}$, the universal coefficient exact sequence over the PID $B$ reads
\[
  0 \longrightarrow \overline{\Ext^1_B(H_1(Z; B_\rho), B)} \longrightarrow H^2(C_\rho^\vee(Z)) \longrightarrow \overline{\Hom_B(H_2(Z; B_\rho), B)} \longrightarrow 0,
\]
where the $\Hom_B$ term vanishes because $H_2(Z; B_\rho)$ is $B$-torsion. Thus $i^*$ is naturally identified with $(i_*)^\vee \colon H_1(V; B_\rho)^\vee \to H_1(Y; B_\rho)^\vee$, where $N^\vee = \overline{\Ext^1_B(N, B)}$. For any short exact sequence $0 \to N_1 \to N_2 \to N_3 \to 0$ of finitely generated torsion $B$-modules, $\Hom_B(N_1, B) = 0$ and $\Ext^2_B(N_3, B) = 0$ (as $B$ has global dimension one), so $N \mapsto N^\vee$ is contravariantly exact on finitely generated torsion $B$-modules. Factoring $i_* \colon H_1(Y; B_\rho) \twoheadrightarrow I \hookrightarrow H_1(V; B_\rho)$ shows that $H_1(V; B_\rho)^\vee \twoheadrightarrow I^\vee$ is surjective and $I^\vee \hookrightarrow H_1(Y; B_\rho)^\vee$ is injective, whence $\ker(i_*) = \im(\partial) \cong \im((i_*)^\vee) \cong I^\vee$, giving~\eqref{eq:exact}. Resolving cyclic torsion summands $0 \to B \xrightarrow{g} B \to B/(g) \to 0$ gives $(B/(g))^\vee \cong B/(g^\dagger)$, so $\ord_B(I^\vee) \Is (\ord_B I)^\dagger$, $\ord_B H_1(Y; B_\rho) \Is (\ord_B I)(\ord_B I)^\dagger$, and self-reciprocal irreducibles $\pi \Is \pi^\dagger$ occur with equal multiplicity in $\ord_B I$ and $\ord_B(I^\vee)$.
\end{proof}

Write $P_W = \ker\bigl(A_{\Q} \to A_W \otimes_{\Z} \Q\bigr)$. Note that its annihilator in $\Hom_{\Q}(A_{\Q}, \Q) \cong H^1(M_\infty;\Q)$ is precisely $\im\bigl(H^1(W_\infty;\Q) \to H^1(M_\infty;\Q)\bigr)$. Whenever $A_{\Q} \cong \La / (P^4)$ and $P \in \Q[t]$ factors as a product $P = Q_1 \cdots Q_s$ of distinct self-reciprocal irreducibles ($Q_j \Is Q_j^\dagger$), the Chinese remainder theorem decomposes $A_{\Q} \cong \bigoplus_{j=1}^s \La / (Q_j^4)$, and Lemma~\ref{lem:duality-exact}(2) forces $P_W$ to have $Q_j$-length two in each cyclic summand $\La / (Q_j^4)$. Because $Q_j^2 \La / (Q_j^4)$ is the unique submodule of length two in $\La / (Q_j^4)$, we obtain
\begin{equation}\label{eq:unique}
  P_W = P^2 A_{\Q}.
\end{equation}

\subsection{Lifting rational quotients up prime-power towers}\label{subsec:rational-lift}

For any nonzero Laurent polynomial $f(s) \in E[s^{\pm 1}]$ over a conjugation-stable subfield $E\subset\C$ and any integer $b \ge 1$, clear negative powers of $s$ by multiplying by a power of $s$ so that $f_0(s) = s^a f(s) \in E[s]$ satisfies $f_0(0) \neq 0$ (taking $f_0(s) = f(s)$ if $f$ is already a nonzero constant), and define
\begin{equation}\label{eq:powering}
  f^{[b]}(T) = \Res_s\bigl(s^b - T,\, f_0(s)\bigr) \in E[T].
\end{equation}
With this convention, $f^{[b]}(T) = \det_{E[T]}\bigl(m_{f_0(s)} \text{ on } E[T][s]/(s^b - T)\bigr) = \prod_{\theta^b = T} f_0(\theta)$ raises every nonzero root of $f$ to the $b$th power while preserving multiplicities. Multiplicativity of the resultant and commutation of $z \mapsto z^b$ with $z \mapsto \bar{z}^{-1}$ imply $(g g^\dagger)^{[b]} \Is g^{[b]} (g^{[b]})^\dagger$ for every nonzero $g \in E[s^{\pm 1}]$.

\begin{proposition}\label{prop:lift}
Let $P \in \Z[t]$ be a monic polynomial with unit constant term $P(0) = \pm 1$ dividing $t^l - 1$ in $\Z[t]$ for some $l \ge 1$. Let $\varphi \in \Hom_{\Z}(A, \Z)$ be an integral functional whose rational extension $\varphi_{\Q} \colon A_{\Q} \to \Q$ vanishes on $P_W$ and on every primary summand of $A_{\Q}$ coprime to $P$. Suppose that for a prime $q$ and $h \ge 1$, the reduction $\chi = \varphi \bmod q^h$ has exact order $q^h > 1$ and period dividing a multiple $d$ of $l$, so that $\chi$ defines a character of $H_1(\Sigma_d K;\Z) = A / (t^d - 1)A$. Then there exists an integer $k \ge h$ such that
\[
  f_{K,d,\chi}^{[q^r]}(T) \text{ is a norm over } \Q(\zeta_{q^k}) \quad \text{for all sufficiently large } r.
\]
When $q$ is odd, $f_{K,d,\chi}^{[q^r]}(T)$ is a norm over $\Q(\zeta_{q^h})$ for all sufficiently large $r$.
\end{proposition}

\begin{proof}
Compare the coefficient-$q$ extension in Brejevs~\cite[Lemma~7]{Brejevs2026} and the rational image construction in~\cite[package 02, nonslice proof]{MemarzanjanyCerts2026}. Let $(A_W \otimes_{\Z} \Q)_P$ be the sum of the rational primary components of $A_W \otimes_{\Z} \Q$ over the irreducible divisors of $P$ in $\Q[t]$, and let $J = \im\bigl(A_W \to (A_W \otimes_{\Z} \Q)_P\bigr)$ be the projection of $A_W$. Write $j \colon A \to J$ for the induced composite. For any $a \in \ker(j)$, decomposing $a \otimes 1 = a_P + a_\perp$ in $A_{\Q}$ into its $P$-part and its part coprime to $P$ gives $a_P \in P_W$, whence $\varphi(a) = \varphi_{\Q}(a_P) + \varphi_{\Q}(a_\perp) = 0$. Thus $\varphi$ factors through $j(A) \subseteq J$.

Because $W$ has finite CW homotopy type, $A_W$ and hence $J$ are finitely generated over $\Z[t^{\pm 1}]$. Since $(A_W \otimes_{\Z} \Q)_P$ is finitely generated $P$-torsion over $\La$, there exists $b \ge 1$ such that $P(t)^b J = 0$. Because $P(t) \in \Z[t]$ is monic and $P(0) = \pm 1$ is a unit in $\Z$, $P(t)^b$ expresses both high positive and negative powers of $t$ on $J$ as $\Z$-linear combinations of $\{1, t, \dots, t^{b \deg P - 1}\}$. Hence $J$ is finitely generated over $\Z$, and being contained in a $\Q$-vector space it is free abelian of finite rank.

View $\chi_0 = \varphi \bmod q^h$ on $j(A)$ as a homomorphism $j(A) \to \mu_{q^h} \subset \mu_{q^\infty}$, where $\mu_{q^\infty} = \bigcup_{m \ge 1} \mu_{q^m} \subset \C^\times$. Because $\mu_{q^\infty}$ is a divisible abelian group (equivalently, by Smith normal form on $j(A) \subseteq J$), $\chi_0$ extends to a homomorphism $\widetilde{\chi} \colon J \to \mu_{q^\infty}$, allowing $j(A) \subseteq J$ to be non-primitive. Finite generation of $J$ forces $\widetilde{\chi}(J) \subseteq \mu_{q^k}$ for some finite $k \ge h$. Since $P(t) \mid t^l - 1 \mid t^d - 1$ in $\Z[t]$, $P(t)^b J = 0$ implies $(t^d - 1)^b J = 0$. Setting $u = t^d$, the binomial expansion
\[
  t^{d q^r} - 1 = u^{q^r} - 1 = \sum_{m=1}^{b-1} \binom{q^r}{m} (u - 1)^m \quad \text{on } J
\]
and the valuation bound $v_q\binom{q^r}{m} = r - v_q(m) \ge k$ for all $1 \le m < b$ whenever $r$ is sufficiently large yield $(t^{d q^r} - 1)J \subseteq q^k J$. Pulling $\widetilde{\chi}$ back to $A_W$ therefore produces a $t^N$-invariant character on $A_W$ for $N = d q^r$, and assigning $\mu^N \mapsto 1$ defines a unitary character $\widetilde{\chi}_W \colon \pi_1(W_N) \to \mu_{q^k} \subset E_k^\times$ ($E_k = \Q(\zeta_{q^k})$) whose boundary restriction $\chi_N$ on $H_1(\Sigma_N K;\Z) = A / (t^N - 1)A$ is the pullback of $\chi$. Because $A / (t^N - 1)A \twoheadrightarrow A / (t^d - 1)A$ is surjective and $\chi$ has order $q^h > 1$, $\chi_N$ remains nontrivial.

Let $\cO_k = \Z[\zeta_{q^k}]$ and $\mathfrak{q} = (1 - \zeta_{q^k}) \subset \cO_k$, the unique prime ideal above $q$, with $\cO_k / \mathfrak{q} \cong \F_q$. Equip $W_N$ with the rank-one local system $\cO_k[T^{\pm 1}]_{\widetilde{\chi}_W}$ where $\mu^N$ acts by $T$. Reducing a finite free $\cO_k[T^{\pm 1}]$-chain model modulo $\mathfrak{q}$ sends $\zeta_{q^k} \mapsto 1$, trivializing $\widetilde{\chi}_W$ and yielding $C_*(W_N; \F_q[T^{\pm 1}]) = C_*(W_\infty; \F_q)$ restricted along $\F_q[T^{\pm 1}] \hookrightarrow \F_q[t^{\pm 1}]$, $T = t^N$. Because $\F_q[t^{\pm 1}]$ is free of rank $N$ over $\F_q[T^{\pm 1}]$ with basis $1, t, \dots, t^{N-1}$, the localization $\F_q[t^{\pm 1}] \otimes_{\F_q[T^{\pm 1}]} \F_q(T)$ is a finite-dimensional integral domain over $\F_q(T)$, hence a field equal to $\F_q(t)$ (even when $q \mid N$). Lemma~\ref{lem:duality-exact}(1) gives $H_*(W_\infty; \F_q(t)) = 0$, so $H_*(W_N; \F_q(T)) = 0$. Localizing $\cO_k[T^{\pm 1}]$ at $\mathfrak{q}\cO_k[T^{\pm 1}]$ and comparing matrix minors lifts acyclicity to $E_k(T)$ for both $\widetilde{\chi}_W$ and $\overline{\widetilde{\chi}_W}$. By Lemma~\ref{lem:duality-exact}(2) on $(W_N, M_N)$ over $B = E_k[T^{\pm 1}]$, $\ord_{E_k[T^{\pm 1}]} H_1(M_N; E_k[T^{\pm 1}]_{\chi_N})$ is a norm over $E_k$.

We relate the surgery order to $f_{K,d,\chi}$. Compare~\cite[\S\S2.3, 3.4, equation (6)]{Brejevs2026}. For any degree $m \in \{d, N\}$ and nontrivial character $\psi \neq 0$ on $A / (t^m - 1)A$ with values in $E_k^\times$ such that $H_1(M_m; R_\psi)$ is torsion over $R = E_k[s^{\pm 1}]$ ($\mu^m \mapsto s$, for the characters in use at $m=d,N$, this follows also by the same mod-$\mathfrak{q}$ reduction), there is a height-zero loop $\gamma \in \pi_1(X_m)$ with $\psi(\gamma) - 1 \in E_k^\times \subset R^\times$, forcing $H_0(X_m; R_\psi) = H_0(M_m; R_\psi) = 0$. Closed three-manifold Poincaré duality and universal coefficients then give $H_2(M_m; R_\psi) = 0$. On the lifted meridian circle $\widetilde{\mu}_m \subset X_m$, $\mu^m$ acts by $s$, so $H_1(\widetilde{\mu}_m; R_\psi) = 0$ and $H_0(\widetilde{\mu}_m; R_\psi) \cong R / (s - 1)$. In the zero-surgery filling $M = X \cup_{\partial X} (D^2 \times S^1)$, the attaching meridian $\partial D^2 \times \{\mathrm{pt}\} = \lambda$ has height zero and maps to $0 \in A$, while the solid-torus core has height one; hence its preimage in $M_m$ is a single solid torus $D^2 \times \widetilde{\mu}_m$ on which $\lambda$ acts trivially and the core acts by $s$. Excision and K\"unneth yield $H_2(M_m, X_m; R_\psi) \cong R / (s - 1)$ and $H_j(M_m, X_m; R_\psi) = 0$ for $j \neq 2$. The exact sequences of $(X_m, \widetilde{\mu}_m)$ and $(M_m, X_m)$ produce short exact sequences
\begin{gather*}
  0 \longrightarrow H_1(X_m; R_\psi) \longrightarrow H_1(X_m, \widetilde{\mu}_m; R_\psi) \longrightarrow R / (s - 1) \longrightarrow 0,\\
  0 \longrightarrow R / (s - 1) \longrightarrow H_1(X_m; R_\psi) \longrightarrow H_1(M_m; R_\psi) \longrightarrow 0,
\end{gather*}
whence
\begin{equation}\label{eq:normal}
  f_{K,m,\psi}(s) \Is (s - 1)^2 \ord_{E_k[s^{\pm 1}]} H_1(M_m; E_k[s^{\pm 1}]_\psi).
\end{equation}
As in~\cite[Lemma~8]{Brejevs2026}, because $(X_N, \widetilde{\mu}_N) \to (X_d, \widetilde{\mu}_d)$ is the $q^r$-fold cyclic cover corresponding to $T = s^{q^r}$, restricting scalars on the relative chain complex from $E_k[s^{\pm 1}]$ to $E_k[T^{\pm 1}]$ identifies $f_{K,N,\chi_N}(T) \Is f_{K,d,\chi}^{[q^r]}(T)$. Since $(T - 1)^2 = -T(T - 1)(T^{-1} - 1) \Is (T - 1)(T - 1)^\dagger$ is also a norm, \eqref{eq:normal} at $m = N$ shows that $f_{K,d,\chi}^{[q^r]}(T)$ is a norm over $E_k$.

Finally, suppose $q$ is odd, so $d_0 = [E_k : E_h] = q^{k-h}$ is odd ($E_h = \Q(\zeta_{q^h})$). Given $F(T) = f_{K,d,\chi}^{[q^r]}(T) = c T^a g(T) g^\dagger(T)$ with $F \in E_h[T^{\pm 1}]$, $c \in E_k^\times$, and $g \in E_k[T^{\pm 1}] \setminus \{0\}$, every $\sigma \in \Gal(E_k / E_h)$ commutes with complex conjugation on the abelian field $E_k$. Multiplying over $\sigma \in \Gal(E_k / E_h)$ gives $F(T)^{d_0} = \Nm_{E_k/E_h}(c) T^{a d_0} G(T) G^\dagger(T)$ with $G = \prod_\sigma \sigma(g) \in E_h[T^{\pm 1}]$. In the unique factorization domain $E_h[T^{\pm 1}]$, non-self-associate irreducibles $\pi \not\Is \pi^\dagger$ therefore have $d_0 v_\pi(F) = d_0 v_{\pi^\dagger}(F)$, hence $v_\pi(F) = v_{\pi^\dagger}(F)$, while self-associate irreducibles $\pi \Is \pi^\dagger$ have $d_0 v_\pi(F) = 2 v_\pi(G)$ even, forcing $v_\pi(F)$ to be even because $d_0$ is odd. Assembling paired factors and half-powers of self-associate factors exhibits $F(T)$ as a norm over $E_h$.
\end{proof}

\begin{remark}[The degree-six restriction defect]\label{rem:degree-six-defect}
Set $p(t) = t^2 - t + 1$, $B' = (A_W \otimes_{\Z} \Q)_p$, and $I = \im\bigl(A_{\Q,p} \to B'\bigr)$. Rational functionals on $A_{\Q,p}$ vanishing on $P_{W,p}$ and having period six correspond to $\Hom_{\Q}(I / pI, \Q)$, whereas those restricting directly from period-six rational functionals on $W_6$ (that is, from $\Hom_{\Q}(B' / pB', \Q)$) are precisely those annihilating the \emph{degree-six restriction defect}
\begin{equation}\label{eq:defect}
  \ker\bigl(I / pI \longrightarrow B' / pB'\bigr) = \frac{I \cap pB'}{pI},
\end{equation}
since $(t^6 - 1) / p(t) = (t - 1)(t + 1)(t^2 + t + 1)$ acts invertibly on $p$-primary modules. In the algebraic inclusion $I = p(\La / p^2) \subset B' = \La / p^2$, the defect~\eqref{eq:defect} equals the entire space $I / pI$, so only the zero rational character descends directly from $W_6$ even though $I \neq 0$. For a slice disk $D \subset B$, write $\Delta_d$ for the cyclic cover of $B$ branched along $D$. Meridional filling kills $\widetilde{\mu}_d$ on both $\Sigma_d K$ and $\Delta_d$, so~\eqref{eq:defect} likewise governs rational cohomology restriction from $\Delta_6$ to $\Sigma_6 K$. At a finite coefficient ring $R = \Z / q^k \Z$, direct extension over $W_6$ occurs if and only if the character annihilates $\ker\bigl(H_1(\Sigma_6 K; R) \to H_1(W_6; R)/\langle\mu^6\rangle\bigr)$ by finite abelian duality. When $D \subset B^4$ is a \emph{homotopy-ribbon} disk, $\pi_1(X) \twoheadrightarrow \pi_1(W)$ is surjective, forcing $\pi_1(X_\infty) \twoheadrightarrow \pi_1(W_\infty)$, $A \twoheadrightarrow A_W$, $I = B'$, and vanishing defect~\eqref{eq:defect}, so a periodic integral character annihilating $P_W$ descends to $A_W$ with its period and can then be reduced at the original order. For arbitrary locally flat disks, Proposition~\ref{prop:lift} bypasses~\eqref{eq:defect} entirely by climbing the unbranched $q$-power tower $W_{6 q^r}$.
\end{remark}

\subsection{Fixed prime-power coefficients and a finite stopping rule}\label{subsec:fixed-coeff}

We extend the prime-coefficient setting of Brejevs~\cite[Theorem~1 and \S3.1]{Brejevs2026} to an obstruction for the given filling that requires no integral lift of $\chi$ and holds at every prime $q$, including $q = 2$.

\begin{proposition}\label{prop:finite}
For every prime $q$, every $k \ge 1$, and every $d \ge 1$, set $R = \Z / q^k \Z$, $E_k = \Q(\zeta_{q^k})$, and $X_{d,k} = \Hom_{\Z}\bigl(A / (t^d - 1)A, R\bigr)$. There exists a $t$-invariant subgroup $B_{d,k} \subseteq X_{d,k}$ satisfying
\begin{equation}\label{eq:sqrt-bound}
  |B_{d,k}|^2 \ge |X_{d,k}|
\end{equation}
such that for every nonzero $\chi \in B_{d,k}$ (mapped into $\mu_{q^k} \subset E_k^\times$ via $1 \bmod q^k \mapsto \zeta_{q^k}$), $f_{K,d,\chi}^{[q^r]}(T)$ is a norm over $E_k$ for all sufficiently large $r$. The subgroups $B_{d,k}$ map into the corresponding subgroups under covering pullbacks $X_{d,k} \to X_{md,k}$ ($m \ge 1$) and under the coefficient inclusions $\Z / q^k \Z \hookrightarrow \Z / q^{k+1} \Z$ ($a \bmod q^k \mapsto q a \bmod q^{k+1}$). Here the norm field is $E_k$ even when $\chi$ has order smaller than $q^k$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:duality-exact}(1), $H_j(W_\infty; \F_q)$ and $H_j(M_\infty; \F_q)$ are finite for all $j$; filtering $R = \Z / q^k \Z$ by $k$ successive $\F_q$-quotients and applying the long exact homology sequence shows that $H_j(W_\infty; R)$ and $H_j(M_\infty; R)$ are finite sets for all $j \ge 0$. Put $S = R[t^{\pm 1}]$ with involution $t^\dagger = t^{-1}$. For any finite $S$-module $V$ on which $t$ acts by an $R$-automorphism $T \colon V \to V$, consider the sequence of $S$-modules
\[
  0 \longrightarrow S \otimes_R V \xrightarrow{\,t \otimes 1 - 1 \otimes T\,} S \otimes_R V \xrightarrow{\,\pi\,} V \longrightarrow 0, \qquad \pi(t^n \otimes v) = T^n v.
\]
Looking at highest Laurent terms shows that $t \otimes 1 - 1 \otimes T$ is injective, and subtracting elements in its image reduces any element of $\ker(\pi)$ to degree zero, where $\pi(1 \otimes v) = v$, proving exactness. Because $R = \Z / q^k \Z$ is self-injective (the $2$-periodic free resolution alternating $q^i$ and $q^{k-i}$ on $R / (q^i)$ has exact $R$-dual), any degreewise finite-rank free $R$-resolution $P_\bullet \to V \to 0$ remains a projective $S$-resolution $S \otimes_R P_\bullet \to S \otimes_R V \to 0$ whose $S$-dual $\Hom_S(S \otimes_R P_\bullet, S) \cong \Hom_R(P_\bullet, \bigoplus_{n \in \Z} R t^n) \cong \bigoplus_{n \in \Z} \Hom_R(P_\bullet, R) t^n$ has zero cohomology in positive degrees. Thus $\Ext^p_S(S \otimes_R V, S) = 0$ for all $p > 0$. Since $V$ is finite, $(t^{|V|!} - 1)V = 0$ while $t^{|V|!} - 1$ is monic and hence a non-zerodivisor in $S$, so $\Hom_S(V, S) = 0$. Dualizing the length-one acyclic resolution above therefore gives $\Ext^p_S(V, S) = 0$ for all $p \neq 1$, while $\overline{\Ext^1_S(V, S)} \cong V^\# := \Hom_R(V, R)$ with action $(t\alpha)(v)=\alpha(T^{-1}v)$ on this dual. Indeed the dual of the displayed differential is $t-T^*$, where $T^*\alpha=\alpha\circ T$. Its cokernel has $t$ acting by $T^*$ before conjugation. The bar inverts this action. This dual-module convention differs from the forward shift on characters in Definition~\ref{def:conventions}, but the two shifts have the same fixed points and invariant subgroups.

Because $V \mapsto V^\#$ is exact on finite $R$-modules and the universal coefficient spectral sequence $E_2^{p,j} = \overline{\Ext^p_S(H_j(Z_\infty; R), S)} \Rightarrow H^{p+j}(Z; S)$ ($Z \in \{W, M\}$) is concentrated in the single column $p = 1$, twisted Poincar\'e--Lefschetz duality~\cite[Theorem~A.15]{FNOP2025} identifies $\partial \colon H_2(W, M; S) \to H_1(M; S)$ with $(i_*)^\# \colon H_1(W; S)^\# \to H_1(M; S)^\#$. Connectedness of $M_\infty$ and $W_\infty$ makes $H_0(M_\infty;\Z) = H_0(W_\infty;\Z) = \Z$ free, so ordinary universal coefficients give $H_1(M; S) = H_1(M_\infty; R) \cong A / q^k A$ and $H_1(W; S) = H_1(W_\infty; R) \cong A_W / q^k A_W$. Setting $J_k = \im(A / q^k A \to A_W / q^k A_W)$, exactness of $(-)^{\#}$ yields the exact sequence of finite $S$-modules
\[
  0 \longrightarrow J_k^\# \longrightarrow A / q^k A \longrightarrow J_k \longrightarrow 0.
\]
Put $u=t^d$. In comparing duals with character groups below we identify underlying additive groups, tracking invariance under both directions of the shift. Passing to $u$-coinvariants $N_u = N / (u - 1)N$ gives an exact sequence $(J_k^\#)_u \to (A / q^k A)_u \to (J_k)_u \to 0$. By exactness of $(-)^{\#}$, $((J_k^\#)_u)^\#$ is isomorphic to the $u$-invariants $(J_k)^u = \ker(u - 1 \colon J_k \to J_k)$, which on the finite group $J_k$ has the same cardinality as $\coker(u - 1 \colon J_k \to J_k) = (J_k)_u$. Thus $|(J_k^\#)_u| = |(J_k)_u|$, and defining $B_{d,k} = \im\bigl(((J_k)_u)^\# \hookrightarrow ((A / q^k A)_u)^\# = X_{d,k}\bigr)$ yields $|X_{d,k}| = |(A / q^k A)_u| \le |(J_k)_u|^2 = |B_{d,k}|^2$, proving~\eqref{eq:sqrt-bound}. Since $R$ is self-injective, $B_{d,k}$ consists precisely of those $d$-periodic homomorphisms $A \to R$ that extend additively across $A \to A_W$ (without period yet imposed on $A_W$), from which both stated compatibilities are immediate.

Finally, on the finite $R$-module $M_W = A_W / q^k A_W$, Fitting's lemma decomposes $M_W = M_W^{\mathrm{nil}} \oplus M_W^{\mathrm{inv}}$ into stabilized kernel and image submodules on which $\psi = u - 1$ is nilpotent ($\psi^m = 0$) and bijective, respectively. Because $M_W^{\mathrm{inv}}$ is finite, some power $\psi^{ms}$ ($s \ge 1$) acts as the identity on $M_W^{\mathrm{inv}}$ and zero on $M_W^{\mathrm{nil}}$. Hence the projection $\pi_{\mathrm{inv}} = (u - 1)^{ms}$ maps $J_k \subseteq M_W$ into itself, giving $J_k = (J_k \cap M_W^{\mathrm{nil}}) \oplus (J_k \cap M_W^{\mathrm{inv}})$. Any $\chi \in B_{d,k}$ vanishes on $(u - 1)(J_k \cap M_W^{\mathrm{inv}}) = J_k \cap M_W^{\mathrm{inv}}$. Extend $\chi|_{J_k \cap M_W^{\mathrm{nil}}}$ to $M_W^{\mathrm{nil}} \to R$ by self-injectivity of $R$ and set the extension to zero on $M_W^{\mathrm{inv}}$. Since $(u - 1)^m M_W^{\mathrm{nil}} = 0$, the binomial expansion and mod-$(1 - \zeta_{q^k})$ acyclicity argument of Proposition~\ref{prop:lift} apply verbatim at fixed level $k$ to show that $f_{K,d,\chi}^{[q^r]}(T)$ is a norm over $E_k$ for all sufficiently large $r$.
\end{proof}

\begin{lemma}[Stopping rule]\label{lem:stop}
Let $q$ be a prime, $k \ge 1$, $E_k = \Q(\zeta_{q^k})$, and $f(s) = \sum_{j=a}^b c_j s^j \in E_k[s^{\pm 1}]$ a nonzero Laurent polynomial ($c_a \neq 0$, $c_b \neq 0$, $a \le b$) of width $h = b - a$. Let $r_0 \ge 0$ be the least integer satisfying
\begin{equation}\label{eq:stop-bound}
  q^{r_0}(q - 1) > [E_k : \Q]\max(1, h)^2.
\end{equation}
Then $f^{[q^r]}(T)$ is a norm over $E_k$ for all sufficiently large $r$ if and only if $f^{[q^{r_0}]}(T)$ is a norm over $E_k$.
\end{lemma}

\begin{proof}
For $k=1$ and reciprocal input, compare the possibly sharper bound after discarding norm factors in~\cite[Proposition~11]{Brejevs2026}. If $h = 0$, $f$ is a unit and every $f^{[q^r]} \Is 1$ is a norm. Assume $h \ge 1$, let $Z(f) \subset \C^\times$ be the set of nonzero roots of $f$, put $\tau(z) = \bar{z}^{-1}$, and set $R_0 = Z(f) \cup \tau(Z(f)) = Z(f) \cup Z(f^\dagger)$. Because $E_k \subset \C$ is closed under complex conjugation, both $f$ and $f^\dagger$ have coefficients in $E_k$ and width $h$, so every element of $R_0$ has degree at most $h$ over $E_k$, and any pair $\alpha, \beta \in R_0$ satisfies $[E_k(\alpha, \beta) : \Q] \le [E_k : \Q] h^2$. If $\alpha / \beta$ has order $q^j$ with $j \ge 1$, then $\Q(\zeta_{q^j}) \subseteq E_k(\alpha, \beta)$, so $q^{j-1}(q - 1) = \varphi(q^j) \le [E_k : \Q] h^2 < q^{r_0}(q - 1)$, forcing $j - 1 < r_0$ and hence $j \le r_0$.

For each $r \ge r_0$, set $R_r = \{\gamma^{q^r} : \gamma \in R_0\} = Z(f^{[q^r]}) \cup \tau(Z(f^{[q^r]}))$. By the bound $j \le r_0$, the $q$-power map $\psi(z) = z^q$ restricts for every $r \ge r_0$ to a bijection $\psi \colon R_r \xrightarrow{\sim} R_{r+1}$ preserving root multiplicities $m_{f^{[q^{r+1}]}}(\psi(z)) = m_{f^{[q^r]}}(z)$ and commuting with both $\tau$ and every field automorphism $\sigma \in \Aut(\C / E_k)$. In the UFD $E_k[T^{\pm 1}]$, a polynomial $P = f^{[q^r]}$ is a norm over $E_k$ if and only if $m_P(z) = m_P(\tau(z))$ for all $z \in R_r$ and $m_P(z)$ is even whenever $\tau(z) \in \Aut(\C / E_k) \cdot z$. Because $R_r$ is stable under $\Aut(\C / E_k)$ and $\tau$, the equivariant multiplicity-preserving bijection $\psi \colon R_r \xrightarrow{\sim} R_{r+1}$ preserves both conditions in both directions for all $r \ge r_0$.
\end{proof}

Lemma~\ref{lem:stop} bounds only the algebraic norm test on $f$; the covering exponent $r$ required in Proposition~\ref{prop:lift} or Proposition~\ref{prop:finite} for the character to extend over the four-manifold $W_{d q^r}$ depends on $A_W$ and may exceed $r_0$.

\section{Primary-length duality, longest blocks, and the degree-six lattice}\label{sec:six}

At covering degree $d = 6$, among the cyclotomic divisors of $t^6 - 1 = (t - 1)(t + 1)(t^2 + t + 1)(t^2 - t + 1)$, only $p(t) = \p(t) = t^2 - t + 1$ satisfies $|p(1)| = 1$; since $|\Delta_K(1)| = 1$, no other irreducible factor of $t^6 - 1$ can divide $\Delta_K(t)$ in $\Q[t^{\pm 1}]$. Let $D = H^1(M_\infty;\Q)_p$ denote the $p$-primary summand of $H^1(M_\infty;\Q)$, let $L = D \cap \im\bigl(H^1(W_\infty;\Q) \to H^1(M_\infty;\Q)\bigr)$ be the infinite-cover restriction subspace from the integral homology circle filling $W$, and set $S = D[p] = \ker(p \colon D \to D)$. Under the splitting~\eqref{eq:cover-split}, $S$ identifies canonically with $H^1(\Sigma_6 K;\Q)$. Fix a smooth capped Seifert surface $\widehat{F} \subset M$ (obtained by capping a Seifert surface $F \subset X$ with a meridian disk of the zero-surgery solid torus) and choose a lift $\widehat{F} \subset M_\infty$. Define the alternating rational bilinear form on $H^1(M_\infty;\Q)$ by
\begin{equation}\label{eq:omega-def}
  \Omega(x, y) = \langle x \smile y, [\widehat{F}] \rangle \in \Q.
\end{equation}

\subsection{Milnor duality and the longest-block inclusion}\label{subsec:milnor-gap}

\begin{lemma}\label{lem:milnor}
The restriction of $\Omega$ to $D$ is nonsingular and satisfies $\Omega(tx, ty) = \Omega(x, y)$ and $L = L^\perp$ inside $D$. On the first layer $S = D[p]$, the radical of $\Omega|_S$ is $\rad(\Omega|_S) = S \cap pD$.
\end{lemma}

\begin{proof}
We recall the compact-support cellular cochain derivation of Milnor duality on the closed smooth three-manifold $M$~\cite[\S4, pp.~123--126]{Milnor1968} (compare Conway and Nagel~\cite[\S\S3--5]{ConwayNagel2020}). Triangulate $M$ compatibly with the two-sided closed surface $\widehat{F}$ and lift to $M_\infty$. In cellular cochains $C^*(M_\infty;\Q)$, consider the direct limits $C_+^*$ and $C_-^*$ of cochains supported strictly above or strictly below some varying deck height. Choosing one cell lift per orbit identifies $C_+^*$ and $C_-^*$ with the finite $\La$-cochain model tensored over $\La$ with the formal Laurent series fields $\Q((t))$ and $\Q((t^{-1}))$; since $\Frac(\La) = \Q(t)$ embeds in both series fields and $H_*(M_\infty; \Q(t)) = 0$ by Lemma~\ref{lem:duality-exact}(1), both $C_+^*$ and $C_-^*$ are acyclic. Their sum is $C^*(M_\infty;\Q)$ and their intersection is the compactly supported complex $C_c^*(M_\infty;\Q)$, so the Mayer--Vietoris connecting map gives an isomorphism $\delta \colon H^1(M_\infty;\Q) \xrightarrow{\sim} H_c^2(M_\infty;\Q)$. Splitting a $1$-cocycle $y$ via the indicator step function $\eta$ of the half-space bounded by $\widehat{F}$ identifies $\delta([y])$, up to sign, with $[y \smile \delta\eta]$, where the compactly supported $1$-cocycle $\delta\eta$ is Poincar\'e dual in $M_\infty$ to $[\widehat{F}]$. Compact-support Poincar\'e duality on the oriented three-manifold $M_\infty$ therefore makes $\Omega$ nonsingular on $H^1(M_\infty;\Q)$.

Because $t\widehat{F}$ and $\widehat{F}$ cobound a compact fundamental domain in $M_\infty$, $t_*[\widehat{F}] = [\widehat{F}]$ in $H_2(M_\infty;\Q)$, giving $\Omega(tx, ty) = \langle x \smile y, t_*[\widehat{F}] \rangle = \Omega(x, y)$ and $\Omega(f(t)x, y) = \Omega(x, f(t^{-1})y)$ for all $f \in \La$. Since $p(t^{-1}) = t^{-2} p(t)$ is self-reciprocal, any primary summand $H^1(M_\infty;\Q)_q$ with $\gcd(q, p) = 1$ also has $\gcd(q(t), p(t^{-1})) = 1$, so $p(t^{-1})$ acts invertibly on it and $D$ splits $\Omega$-orthogonally from all other primary components; hence $\Omega|_D$ is nonsingular.

In the covering exact sequence for $W_\infty \to W$, $H_3(W;\Q) = 0$ makes $t - 1 \colon H_2(W_\infty;\Q) \to H_2(W_\infty;\Q)$ injective. Pushing $(t - 1)[\widehat{F}] = 0$ forward along $i \colon M_\infty \hookrightarrow W_\infty$ gives $(t - 1)i_*[\widehat{F}] = 0$, hence $i_*[\widehat{F}] = 0$ in $H_2(W_\infty;\Q)$. Naturality of cup products yields $\Omega(i^* u, i^* v) = \langle u \smile v, i_*[\widehat{F}] \rangle = 0$, so $L$ is $\Omega$-isotropic. Under $\Hom_{\Q}(-, \Q)$, $L$ is the annihilator of $P_{W,p} = \ker(A_{\Q,p} \to (A_W \otimes \Q)_p)$, which by Lemma~\ref{lem:duality-exact}(2) has half the rational dimension of $A_{\Q,p}$; thus $\dim_{\Q} L = \frac{1}{2}\dim_{\Q} D$ and $L = L^\perp$. Finally, $\Omega(p(t)z, y) = \Omega(z, t^{-2} p(t)y) = 0$ for all $z \in D$ and $y \in S = D[p]$ shows $pD \subseteq S^\perp$, and $\dim_{\Q}(pD) = \dim_{\Q} D - \dim_{\Q} D[p] = \dim_{\Q} S^\perp$ gives $S^\perp = pD$, whence $\rad(\Omega|_S) = S \cap S^\perp = S \cap pD$.
\end{proof}

\begin{proposition}[Longest-block inclusion]\label{prop:gap}
Suppose that $D = H^1(M_\infty;\Q)_p$ decomposes into cyclic $\La$-summands whose maximum $p$-length $e \ge 1$ occurs with multiplicity one and strictly exceeds the second-largest block length $b \ge 0$ (setting $b = 0$ when $D$ is cyclic). Then
\begin{equation}\label{eq:gap-inclusion}
  p^{\,e - \lceil (e - b)/2 \rceil} D \subseteq L.
\end{equation}
In particular, since $e > b$ implies $e - \lceil (e - b)/2 \rceil \le e - 1$, every rational functional in the last nonzero layer $p^{e-1} D$ belongs to $L$.
\end{proposition}

\begin{proof}
Write $D = U \oplus V_0$ with $U \cong \La / (p^e)$ and $p^b V_0 = 0$. We claim $\Omega|_U$ is nonsingular. Otherwise $\rad(\Omega|_U) = U \cap U^{\perp_U}$ is a nonzero $\La$-submodule of $U \cong \La / (p^e)$ and therefore contains the unique minimal nonzero submodule $p^{e-1} U$. Because $e > b$ implies $e - 1 \ge b$, we also have $p^{e-1} V_0 = 0$, so $\Omega(p^{e-1} u, v) = \Omega(u, t^{-2(e-1)} p^{e-1} v) = 0$ for all $u \in U$ and $v \in V_0$. Thus $p^{e-1} U$ would be orthogonal to all of $D = U \oplus V_0$, contradicting Lemma~\ref{lem:milnor}.

Nonsingularity of $\Omega|_U$ yields an orthogonal decomposition $D = U \oplus V$ with $V = U^\perp \cong D / U \cong V_0$, so $p^b V = 0$. Let $\pi_U \colon D \to U$ be the orthogonal projection; its image $\pi_U(L)$ is a $\La$-submodule of $U \cong \La / (p^e)$, so $\pi_U(L) = p^a U$ for a unique integer $0 \le a \le e$. By Lemma~\ref{lem:milnor}, $u \in L \cap U$ if and only if $(u, 0) \in L^\perp$, which holds if and only if $u \in (p^a U)^{\perp_U} = \ker(p^a \colon U \to U) = p^{e-a} U$. For every $x = (u, v) \in L$, applying $p^b$ kills $v \in V$ and sends $p^b x = (p^b u, 0) \in L \cap U = p^{e-a} U$; as $u$ ranges over $\pi_U(L) = p^a U$, this gives $p^{a+b} U \subseteq p^{e-a} U$ in $\La / (p^e)$. If $a + b < e - a$, then $a + b < e - a \le e$ would make $p^{a+b} U \supsetneq p^{e-a} U$, impossible. Hence $2a \ge e - b$, so $a \ge \lceil (e - b)/2 \rceil$ and $e - a \le e - \lceil (e - b)/2 \rceil$. Setting $c = e - \lceil (e - b)/2 \rceil$, we have $c - b = (e - b) - \lceil (e - b)/2 \rceil = \lfloor (e - b)/2 \rfloor \ge 0$, so $p^c V = 0$ and $p^c D = p^c U \subseteq p^{e-a} U = L \cap U \subseteq L$.
\end{proof}

When $D \cong \La / (p^e)$ is cyclic ($b = 0$), $\dim_{\Q} D = 2e$ has half-dimension $e$ divisible by $\deg p = 2$, so $e$ is even and Proposition~\ref{prop:gap} forces $p^{e/2} D = \ker(p^{e/2}) = L$ (recovering~\eqref{eq:unique} at $e = 4$); any integral functional there reduces modulo a prime $q$ to a character of period dividing $6 q^s$ whenever $q^s \ge e/2$, since $(t^6 - 1)^{q^s} \equiv t^{6 q^s} - 1 \pmod q$. When $D$ has primary block lengths $[1, 1, 2]$ ($b_1(\Sigma_6 K) = 6$, $e = 2$, $b = 1$), Proposition~\ref{prop:gap} forces $pD \subseteq L$; since $p^2 D = 0$, $pD = S \cap pD = \rad(\Omega|_S)$ is the entire two-dimensional rational radical on $S$ (equivalently, if $L \cap pD$ were zero, then $pL \subseteq L \cap pD = 0$ would imply $L \subseteq S$, projecting to an impossible four-dimensional isotropic subspace of the four-dimensional symplectic quotient $S / \rad(\Omega|_S)$).

\subsection{Saturated Eisenstein lines and failure of the naive half-dimensional claim}\label{subsec:rank-four}

Let $\cO = \Z[t] / (p(t)) = \Z[\zeta_6]$ be the Eisenstein ring of integers, which is a Euclidean domain, and set $H = H^1(\Sigma_6 K;\Z) = \Hom_{\Z}(A / (t^6 - 1)A, \Z)$. Normalize an integral alternating form by dividing its matrix by the positive gcd of its entries if any is nonzero, and leave the zero form unchanged. The ideal generated by the entries is independent of the integral basis. For marked Blanchfield residue lines in the split rational case compare~\cite[Lemma~407 and Corollary~408]{Tark2026}.

\begin{proposition}\label{prop:eisenstein-lines}
Suppose $D = H^1(M_\infty;\Q)_p \neq 0$, and let $q \in \{5, 7\}$.
\begin{enumerate}
\item[(1)] The integral cohomology $H$ is a finitely generated free $\cO$-module, $H \cap L[p]$ is a nonzero $\cO$-saturated submodule containing a primitive rank-one $\cO$-direct summand of $H$, and reduction modulo $q$ yields at least one free $(\cO / q\cO)$-direct summand of rank one in $H / qH$ on which the content-normalized reduction of $\Omega|_H$ vanishes and every nonzero character satisfies Proposition~\ref{prop:lift} with $l = d = 6$ and $h = 1$.
\item[(2)] When $b_1(\Sigma_6 K) = 4$ ($\operatorname{rank}_{\cO} H = 2$), $H / qH$ contains exactly $26$ free $(\cO / 5\cO)$-lines at $q = 5$ and $64$ free $(\cO / 7\cO)$-lines at $q = 7$. When the content-normalized reduction of $\Omega|_H$ modulo $q$ has $\F_q$-rank $4$, $2$, or $0$, the number of isotropic free $(\cO / q\cO)$-lines is $(6, 8)$, $(1, 15)$, or $(26, 64)$ at $(q = 5, q = 7)$, respectively.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), $H$ is finitely generated over $\Z$, torsion-free, and killed by $p(t)$ because $H \otimes_{\Z} \Q = S = D[p]$; $H$ embeds in the vector space $S$ over $\Q[t]/(p)$, so is also $\cO$-torsion-free. Over the PID $\cO$, every finitely generated torsion-free module is free. Because $D \neq 0$ implies $\dim_{\Q} L = \frac{1}{2}\dim_{\Q} D > 0$ and $L$ is a $p$-primary torsion $\La$-module, its socle $L[p] = L \cap S$ is nonzero. Since $H / (H \cap L[p])$ embeds into the torsion-free $\cO$-module $S / L[p]$, $H \cap L[p]$ is $\cO$-saturated in $H$, hence an $\cO$-direct summand of positive rank, and contains a rank-one $\cO$-direct summand $\cO v_0$ of $H$. Dividing a nonzero integral Gram matrix of $\Omega|_H$ by its integer content preserves vanishing on $\cO v_0$, so $\cO v_0 \bmod q$ is an isotropic free rank-one $(\cO / q\cO)$-summand of $H / qH$. Every nonzero element on $\cO v_0 \bmod q$ lifts to an integral functional in $H \cap L[p] \subset \Hom_{\Z}(A / (t^6 - 1)A, \Z)$ vanishing rationally on $P_{W,p}$ and on all primary summands coprime to $p$ (as $t^6 - 1$ acts invertibly on coprime summands dividing $\Delta_K$), so Proposition~\ref{prop:lift} applies with $P = p$, $l = d = 6$, and $h = 1$.

For~(2), write $\Omega_q$ for the normalized reduction. At the inert prime $q=5$ we have $\cO/5\cO=\F_{25}$ and $|\mathbb P^1(\F_{25})|=25+1=26$. The plane spanned by $v,tv$ is isotropic exactly when $\Omega_5(v,tv)=0$. On $\F_{25}^2$ define
\[
  h(u,w)=\Omega_5(u,tw)-t\Omega_5(u,w).
\]
Since $t^2=t-1$, $\bar t=1-t$ and $\Omega_5(tu,tw)=\Omega_5(u,w)$, substitution gives $h(tu,w)=t h(u,w)$ and $h(w,u)=\overline{h(u,w)}$. The coefficients of $1,t$ show that the radicals of $h$ and $\Omega_5$ agree. A nonzero Hermitian form has a vector of nonzero norm by polarization (apply the diagonal identity to $u+w$ and $u+tw$). Splitting off such a vector diagonalizes the form. At rank two over $\F_{25}$ the equation in projective coordinates becomes $\Nm_{\F_{25}/\F_5}(x/y)=-b/a$ for the two nonzero diagonal entries $a,b\in\F_5^\times$. The cyclic group of order $24$ maps onto $\F_5^\times$ by sixth powers with kernel of size six. At rank one only the radical line works, and at rank zero all $26$ lines work.

At the split prime $q = 7$, $p(t) \equiv (t - 3)(t - 5) \pmod 7$, so $\cO / 7\cO \cong \F_7 \times \F_7$ decomposes $H / 7H = V_3 \oplus V_5$ into two-dimensional eigenspaces $V_3 = \ker(t - 3)$ and $V_5 = \ker(t - 5)$ (a nonzero vector in just one eigenspace generates an $\F_7$-line there, a simple $(\cO/7\cO)$-module). A free $(\cO / 7\cO)$-line is uniquely a pair $(\ell_3, \ell_5) \in \mathbb{P}(V_3) \times \mathbb{P}(V_5)$, giving $8 \times 8 = 64$ free lines, spanned over $\F_7$ by $(v, tv)$ whenever $v = v_3 + v_5$ has both components nonzero. Since $3 \cdot 5 \equiv 1 \pmod 7$ and $\Omega_7(tx, ty) = \Omega_7(x, y)$, both $V_3$ and $V_5$ are $\Omega_7$-isotropic and $\Omega_7$ reduces to a bilinear pairing $V_3 \times V_5 \to \F_7$: when $\Omega_7$ has $\F_7$-rank $4$, the pairing is nondegenerate and each $\ell_3 \in \mathbb{P}(V_3)$ determines a unique $\ell_5 = \ell_3^\perp \in \mathbb{P}(V_5)$ ($8$ lines); when $\Omega_7$ has $\F_7$-rank $2$ with one-dimensional left and right radicals $R_3 \subset V_3$ and $R_5 \subset V_5$, $\Omega_7(\ell_3, \ell_5) = 0$ holds if and only if $\ell_3 = R_3$ or $\ell_5 = R_5$, yielding $8 + 8 - 1 = 15$ lines; at rank $0$ all $64$ free lines are isotropic.
\end{proof}

Restriction from a branched disk cover to the boundary, pulled back along $A\to A/(t^6-1)A$, factors through $A_W$ and hence lands in $L\cap S$ over $\Q$. It is therefore always isotropic by Lemma~\ref{lem:milnor}. Its dimension can exceed half the boundary dimension when the form on $S$ is degenerate. Here and below $\Delta_6$ denotes the cover of the ambient four-ball branched along the disk.

\begin{proposition}\label{prop:k8n1-counterexample}
Let $K_0 = \id{K8n1}$ be the eight-crossing knot defined by the planar diagram in Appendix~\ref{app:seeds}. Then $\Delta_{K_0}(t) \Is p(t)^2$, $\dim_{\Q} H^1(\Sigma_6 K_0;\Q) = 2$, and $K_0$ bounds an explicit one-saddle smooth ribbon disk $D_0 \subset B^4$ for which the restriction map $H^1(\Delta_6;\Z) \to H^1(\Sigma_6 K_0;\Z)$ from the sixfold branched cover of $D_0$ is surjective of full rank~$2$. Taking the connected sum $K_0 \mathbin{\#} K_0$ with boundary-sum ribbon disk $D_0 \natural D_0$ yields $\dim_{\Q} H^1(\Sigma_6(K_0 \mathbin{\#} K_0);\Q) = 4$ with restriction image of full rank~$4$ (in particular, the whole space is $\Omega$-isotropic, with twice the proposed half dimension).
\end{proposition}

\begin{proof}
Direct Fox calculation on the eight-row planar diagram of \id{K8n1} in Appendix~\ref{app:seeds} (numbered $0,\dots,7$ with edge labels $1,\dots,16$) gives $\Delta_{K_0}(t) = t^4 - 2t^3 + 3t^2 - 2t + 1 = p(t)^2$ and $A_{\Q}(K_0) \cong \La / (p^2)$, so $\dim_{\Q} H^1(\Sigma_6 K_0;\Q) = 2$. Perform one oriented saddle move at crossing~$4 = [11,6,12,7]$, identifying arc pairs $(7,11)$ and $(6,12)$. Crossing~$3 = [5,6,6,13]$ becomes a curl; removing it identifies $(5,13)$. Retaining original crossing indices, crossings~$0 = [4,2,5,1]$ and~$7 = [5,16,14,1]$ now form a Reidemeister~II bigon on edges $(5,1)$, identifying $(4,14)$ and $(2,16)$; crossings~$1 = [2,8,3,7]$ and~$6 = [15,10,2,7]$ then form a second Reidemeister~II bigon on $(2,7)$, identifying $(3,15)$ and $(8,10)$; and the remaining pair of crossings~$2 = [8,4,9,3]$ and~$5 = [9,4,8,3]$ has one component passing strictly over the other, separating into a two-component unlink. Capping the two unknotted circles with disjoint local minima gives a smooth ribbon disk $D_0 \subset B^4$ having one saddle and exterior $W_0 = B^4 \setminus \operatorname{int}(\nu(D_0))$.

Turning the disk movie upside down attaches exterior handles of indices two and three (the saddle gives a two-handle and each minimum a three-handle). Thus $\pi_1(X_{K_0}) \twoheadrightarrow \pi_1(W_0)$ is surjective, hence $\pi_1(X_{K_0,\infty}) \twoheadrightarrow \pi_1(W_{0,\infty})$ and $A(K_0) \twoheadrightarrow A_{W_0}$ are surjective. By Lemma~\ref{lem:duality-exact}(2), $A_{W_0} \otimes \Q$ has $p$-length one, so $A_{W_0} \otimes \Q \cong \La / (p)$, and the induced map
\[
  A(K_0) / (t^6 - 1)A(K_0) \relbar\joinrel\twoheadrightarrow A_{W_0} / (t^6 - 1)A_{W_0}
\]
is a surjection between finitely generated abelian groups of equal rank two. Its kernel is torsion, so every integral functional on the source factors uniquely through the target. Meridional filling and~\eqref{eq:cover-split} identify the resulting isomorphism on duals with $H^1(\Delta_6;\Z)\to H^1(\Sigma_6 K_0;\Z)$. The disk boundary sum glues along a three-ball with a trivial properly embedded arc, whose connected cyclic branched cover is a ball. Mayer--Vietoris thus doubles both groups and the restriction map. On the sum $D\cong(\La/(p^2))^2$, so $S=pD$ and the form on $S$ vanishes by Lemma~\ref{lem:milnor}.
\end{proof}

Note how Proposition~\ref{prop:k8n1-counterexample} reconciles with Lemma~\ref{lem:milnor}: on \id{K8n1}, the primary module $D = H^1(M_\infty;\Q)_p \cong \La / (p^2)$ has $\Q$-dimension four, and the infinite-cover restriction image $L \subset D$ has half-dimension two and equals $S = D[p] = pD$, while the finite-cover cohomology $H^1(\Delta_6;\Q)$ has dimension two because $(I \cap pB') / pI = 0$ when $B' = I \cong \La / (p)$.

\section{Diagram equations, integral cup computation, and the finite-field residue test}\label{sec:diagram-cert}

We now work without assuming a filling. The deck invariance of~\eqref{eq:omega-def} only uses the region between two successive lifts of the capped surface. In the computations a diagram determines a recurrence system, an integral alternating matrix, and finite-field tests on chosen characters.

\subsection{Planar diagrams, lifted recurrence systems, and the Heisenberg cup formula}\label{subsec:cup-formula}

Following the Knot Atlas planar-diagram convention~\cite{KnotAtlasPD}, an $n$-crossing knot diagram ($n\ge2$ here) is given by $n$ four-tuples $(a, b, c, d)$ of cyclic edge labels in $\{0, \dots, 2n-1\}$ or $\{1, \dots, 2n\}$, listing the four incident edges counterclockwise starting at the incoming underpass $a$. Orientation along the component makes $c$ the cyclic successor of $a$, while exactly one of $b, d$ is the cyclic successor of the other; moreover, every edge label occurs once as a tail and once as a head, and the local rotation system has $n + 2$ faces ($S^2$ Euler characteristic~$2$). Sort the $n$ incoming underpass labels $a$ in increasing numerical order to index the $n$ Wirtinger overarcs $0, 1, \dots, n-1$, assigning each edge to the unique arc whose terminal underpass occurs first at or after that edge along the knot orientation. At a crossing $(a, b, c, d)$ with overarc $o$, incoming underarc $i$, and outgoing underarc $i + 1 \bmod n$, set $\epsilon = +1$ if $b$ is the cyclic successor of $d$, and $\epsilon = -1$ if $d$ succeeds $b$. Choosing consistent height-one Wirtinger meridians $x_0, \dots, x_{n-1}$ so that the crossing with $\epsilon=+1$ acts by left conjugation yields
\begin{equation}\label{eq:wirtinger}
  x_{i+1} = x_o^\epsilon x_i x_o^{-\epsilon}, \qquad x_o x_u = x_v x_o, \qquad
  (u, v) = \begin{cases} (i, i+1) & \text{if } \epsilon = +1,\\ (i+1, i) & \text{if } \epsilon = -1, \end{cases}
\end{equation}
with indices $i + 1$ taken modulo $n$ (inverting all meridians simultaneously interchanges the left and right conjugation conventions without affecting primary lengths, isotropy, or polynomial norms).

In the infinite cyclic cover $X_\infty$, contract the lifted basepoint meridian line corresponding to $x_0$. A $1$-cocycle functional $C$ assigns integers $C_r(j) \in \Z$ to the height-$j$ lift of $x_r$ ($0 \le r < n$, $j \in \Z$) subject to $C_0(j) = 0$ and the lifted boundary equations of~\eqref{eq:wirtinger}:
\begin{equation}\label{eq:row}
  C_o(j) - C_v(j) + C_u(j+1) - C_o(j+1) = 0 \qquad (\forall j).
\end{equation}
For a functional killed by $p(t)^k = (t^2 - t + 1)^k$, specifying $2k$ consecutive values $(C_r(0), \dots, C_r(2k-1))$ on each nonmeridional arc $r \in \{1, \dots, n-1\}$ uniquely determines $C_r(j)$ for all $j \in \Z$ via the monic unit-constant recurrence $p(t)^k$, and verifying~\eqref{eq:row} for $j = 0, \dots, 2k-1$ implies~\eqref{eq:row} for all $j \in \Z$. If $D = H^1(M_\infty;\Q)_p$ has primary block lengths $e_1, \dots, e_s$, the rational solution space of this $2k(n-1)$-variable homogeneous integer system has dimension $2 \sum_{r=1}^s \min(k, e_r)$, while the multiplicity of $p(t)$ in the ordinary one-sheet Alexander minor $\Delta_K(t)$ equals $\sum_{r=1}^s e_r$; computing exact integer ranks for $k = 1, 2, \dots$ and interpolating $\Delta_K(t)$ via Bareiss integer elimination recovers the partition $(e_1, \dots, e_s)$ deterministically. At $k=1$, any integral solution tuple of full rational rank whose matrix of initial values remains of full rank modulo a prime $q$ has a unit maximal minor in $\Z_{(q)}$, hence generates the localized lattice $H \otimes_{\Z} \Z_{(q)}$ and induces a basis of $H / qH$.

\begin{lemma}\label{lem:heisenberg-cup}
Let $X, Y$ be two $6$-periodic integral solutions of~\eqref{eq:row} with $X_0 = Y_0 = 0$. For $i \in \{0, \dots, n-1\}$, set $z_i = (X_i, Y_i) \in \Z^6 \times \Z^6$, let $T$ shift indices forward by one modulo~$6$ ($(TX_i)(j) = X_i(j + 1 \bmod 6)$), and define the alternating pairing on $\Z^6 \times \Z^6$ by
\[
  [z, z'] = \sum_{j \bmod 6} \bigl(X(j) Y'(j) - Y(j) X'(j)\bigr).
\]
In the associative central-extension group $\Z \times (\Z^6 \times \Z^6) \times \Z$ with multiplication
\[
  (h, z, w)(h', z', w') = \bigl(h + h',\, z + T^h z',\, w + w' + [z, T^h z']\bigr),
\]
solve successively along the component traversal $i = 0, \dots, n-1$ from $w_0 = 0$ via
\begin{equation}\label{eq:heisenberg-pot}
  w_{i+1} - w_i = \epsilon_i\bigl([z_{o_i}, T z_{u_i}] - [z_{v_i}, T z_{o_i}]\bigr),
\end{equation}
verifying closure $w_n = 0$, and evaluate the product in traversal order of $(1, z_{o_i}, w_{o_i})^{-\epsilon_i}$ multiplied by $(1, 0, 0)^{\sum_i \epsilon_i}$. Then the resulting element has the form $(0, 0, z_{\mathrm{cent}})$ with $z_{\mathrm{cent}} = \pm 12\,\Omega(X, Y)$, for a single universal sign $\pm 1$ independent of $(X, Y)$. Replacing $[z, z']$ by the unsymmetrized bilinear cocycle $c(z, z') = \sum_{j \bmod 6} X(j) Y'(j)$ yields $(0, 0, \pm 6\,\Omega(X, Y))$.
\end{lemma}

\begin{proof}
Bilinearity and $T$-invariance of $[z, z']$ make the group multiplication associative. Setting $x_i = (1, z_i, w_i)$, the relation $x_o x_u = x_v x_o$ holds in the group if and only if $z_o + T z_u = z_v + T z_o$ (which is~\eqref{eq:row}) and $w_o + w_u + [z_o, T z_u] = w_v + w_o + [z_v, T z_o]$, which coincides with~\eqref{eq:heisenberg-pot} for both signs $\epsilon_i \in \{\pm 1\}$; because one Wirtinger relation is a consequence of the remaining $n - 1$ relations in $\pi_1(X)$, closure $w_n = w_0 = 0$ holds automatically and $x_r \mapsto (1, z_r, w_r)$ defines a group homomorphism from $\pi_1(X)$ sending $x_0 \mapsto (1, 0, 0)$. Along the knot traversal, the blackboard framing transports the meridian by successive changes of basing along the underpasses. Indeed $x_{i+1}=(x_{o_i}^{-\epsilon_i})^{-1}x_i x_{o_i}^{-\epsilon_i}$, and the corresponding step of the parallel path passes under the same overarc, so multiplying $\prod_i x_{o_i}^{-\epsilon_i}$ by $x_0^{\sum_i \epsilon_i}$ represents the zero-framed longitude $\lambda$ up to basepoint conjugation (and right multiplication by powers of $(1, 0, 0)$ alters neither the $\Z^6 \times \Z^6$ coordinate nor the central coordinate).

Because $\lambda = \partial F$ is a product $\prod_{r=1}^g [a_r, b_r]$ of commutators of a canonical symplectic basis on a genus-$g$ Seifert surface $F \subset X$ (each loop $a_r, b_r$ having height zero), we evaluate the commutator of two height-zero triples $(0, z, w)$ and $(0, z', w')$: since $[z, z] = 0$, $(0, z, w)^{-1} = (0, -z, -w)$ and
\[
  (0, z, w)(0, z', w')(0, -z, -w)(0, -z', -w') = \bigl(0,\, 0,\, 2[z, z']\bigr),
\]
whereas for the unsymmetrized cocycle $c(z, z')$ the commutator central coordinate is $c(z, z') - c(z', z) = [z, z']$. On a height-zero word, the $j$th component of its horizontal coordinate gives its $X,Y$ evaluations starting at height $j$, by the multiplication rule (an inverse edge contributes minus its value one height lower). Summing over $r = 1, \dots, g$ and over the six translates $j \in \{0, \dots, 5\}$ evaluates $\sum_{j=0}^5 \sum_{r=1}^g \bigl((t^j X)(a_r)(t^j Y)(b_r) - (t^j Y)(a_r)(t^j X)(b_r)\bigr) = \pm \sum_{j=0}^5 \Omega(t^j X, t^j Y) = \pm 6\,\Omega(X, Y)$ by deck invariance of $\Omega$ (Lemma~\ref{lem:milnor}), producing $\pm 12\,\Omega(X, Y)$ and $\pm 6\,\Omega(X, Y)$ respectively.
\end{proof}

\subsection{Relative Fox matrices and the quadratic-residue collision test}\label{subsec:residue-test}

Let $C$ be a $d$-periodic solution of~\eqref{eq:row} modulo an odd prime $q$, and put $z = \zeta_q \in E = \Q(\zeta_q)$. Use the presentation complex with one vertex, all $n$ Wirtinger edges and the first $n-1$ relators in \emph{input row order}. The last is redundant. A based map to $X$ identifying the meridian edge with $\mu$ induces a fundamental group isomorphism, also on the corresponding covers. This suffices for twisted $H_0,H_1$ since the universal-cover chains through dimension two give a partial resolution. The exact sequence of the pair then identifies relative $H_1$. All $d$ vertices and the $d$ lifts of the meridian edge are removed in the relative chains. This leaves a square boundary matrix of size $d(n-1)$ from degree two to degree one, computable by Fox derivatives~\cite[pp.~547--551]{Fox1953} or directly as follows. Assigning multiplicative $1$-cocycle weight $z^{C_a(j)} s^{[j = d-1]}$ to the sheet-$j$ lift of $x_a$ (running from sheet $j$ to $j + 1 \bmod d$, where $[j = d-1] \in \{0, 1\}$ is the wrap indicator) satisfies~\eqref{eq:row} on every two-cell, assigns $s$ to $\widetilde{\mu}$, and evaluates $z^{\chi([\gamma])}$ on height-zero loops. Subtracting the lifted paths $x_o x_u$ and $x_v x_o$, the row of $\partial_2$ at crossing $(o, u, v)$ ($0 \le k < n - 1$) and sheet $j \in \{0, \dots, d-1\}$ is
\begin{equation}\label{eq:fox}
  (e_o - e_v)_j + s^{[j = d - 1]}\bigl(z^{C_o(j)} e_u - z^{C_v(j)} e_o\bigr)_{j + 1 \bmod d},
\end{equation}
with all $e_0$ terms deleted. Hence $\det(\partial_2) \in \Z[\zeta_q][s]$ is an ordinary polynomial in $s$ of degree at most $n - 1$ (since $s$ appears only in the $n - 1$ wrap rows $j = d - 1$) representing $f_{K,d,\chi}(s)$ up to units. No $(s - 1)$ factor is divided out.

\begin{lemma}\label{lem:res}
Let $q$ be an odd prime and $\ell$ a prime satisfying $q \parallel \ell + 1$ (that is, $q \mid \ell + 1$ and $q^2 \nmid \ell + 1$). Fix a primitive $q$th root of unity $\bar{z} \in \F_{\ell^2}^\times$, reduce the matrix~\eqref{eq:fox} via $\zeta_q \mapsto \bar{z}$, and let $g(s) \in \F_{\ell^2}[s]$ be its determinant. Suppose that $g \neq 0$, its \emph{measured reduced degree} satisfies $\deg g < q^2$, and there exists $\lambda \in \F_{\ell^2}^\times$ satisfying
\begin{equation}\label{eq:res-conds}
  \lambda^{\ell + 1} = 1, \quad \lambda^{q^2} \neq 1, \quad
  g(\lambda) = 0, \quad g'(\lambda) \neq 0, \quad
  \deg \gcd\bigl(g(s),\, s^{q^2} - \lambda^{q^2}\bigr) = 1.
\end{equation}
Then for every integer $r \ge 0$ and every $k \ge 1$, $f_{K,d,\chi}^{[q^r]}(T)$ is not a norm over $\Q(\zeta_{q^k})$.
\end{lemma}

\begin{proof}
By the odd-degree Galois/UFD descent at the end of Proposition~\ref{prop:lift}, if $f_{K,d,\chi}^{[q^r]}$ were a norm over $\Q(\zeta_{q^k})$ for some $k \ge 1$, it would be a norm over $E_1 = \Q(\zeta_q)$. Because $q \parallel \ell + 1$, $\ell \equiv -1 \pmod q$ has multiplicative order two modulo $q$, so the kernel of $\Z[\zeta_q] \to \F_{\ell^2}$ ($\zeta_q \mapsto \bar{z}$) is a prime ideal $\mathfrak{L}$ of residue field $\F_{\ell^2}$ fixed by complex conjugation ($\zeta_q^{-1} = \zeta_q^\ell$), which induces the $\ell$-power Frobenius $a \mapsto a^\ell$ on $\F_{\ell^2}$.

Let $f(s) \in \Z[\zeta_q][s]$ be the literal determinant of~\eqref{eq:fox}, so $f \bmod \mathfrak{L} = g \neq 0$, and consider
\[
  F_r(T) = \det_{\Z[\zeta_q][T]}\bigl(m_{f(s)} \text{ on } \Z[\zeta_q][T][s] / (s^{q^r} - T)\bigr) \in \Z[\zeta_q][T].
\]
Over $E_1$, $F_r(T) \Is f^{[q^r]}(T)$ (differing only by a sign and a power of $T$ if $s \mid f(s)$). Because $s^{q^r} - T$ is monic in $s$, reduction modulo $\mathfrak{L}$ commutes with this determinant regardless of whether $\deg g < \deg f$ or $g(0) = 0$: writing $g(s) = c_0 s^{d_0} \prod_{i=1}^t (s - \alpha_i)$ in $\overline{\F}_\ell[s]$ with $c_0 \neq 0$, $\alpha_i \neq 0$, and $d_0 + t = \deg g < q^2$, we obtain
\[
  \overline{F}_r(T) := F_r(T) \bmod \mathfrak{L}
  = \prod_{\theta^{q^r} = T} g(\theta)
  = c_0^{q^r}\bigl((-1)^{q^r+1} T\bigr)^{d_0} \prod_{i=1}^t (-1)^{q^r}(\alpha_i^{q^r} - T) \neq 0 \quad \text{in } \F_{\ell^2}[T].
\]
Suppose for contradiction that $F_r(T) = c T^m h(T) h^\dagger(T)$ in $E_1[T^{\pm 1}]$. Scaling $h$ by an element of $E_1^\times$ so that its minimum $\mathfrak{L}$-adic coefficient valuation $\nu_{\mathfrak{L}}(h)$ is zero gives $\nu_{\mathfrak{L}}(h^\dagger) = 0$ (as conjugation fixes $\mathfrak{L}$) and $\nu_{\mathfrak{L}}(h h^\dagger) = 0$ by Gauss's lemma; since $\overline{F}_r \neq 0$ implies $\nu_{\mathfrak{L}}(F_r) = 0$, $c$ is also an $\mathfrak{L}$-adic unit and reduction yields $\overline{F}_r(T) = \bar{c} T^m \bar{h}(T) \bar{h}^\dagger(T)$ in $\F_{\ell^2}[T^{\pm 1}]$, where $\bar{h}^\dagger(T) = \bar{h}^{(\ell)}(T^{-1})$.

Set $\mu = \lambda^{q^r} \in \F_{\ell^2}^\times$. Because $\lambda^{\ell + 1} = 1$, $\mu^{\ell + 1} = 1$ and $\mu^{-\ell} = \mu$, so $(T - \mu)$ divides $\bar{h}(T)$ to the exact same multiplicity as $(T^{-1} - \mu^\ell) = -\mu^\ell T^{-1}(T - \mu)$ divides $\bar{h}^\dagger(T)$; thus $\mu$ must have \emph{even} multiplicity as a root of $\overline{F}_r(T)$. On the other hand, in the product formula for $\overline{F}_r(T)$, the multiplicity of $\mu \neq 0$ equals the number of nonzero roots $\alpha_i$ of $g(s)$ (with multiplicity) satisfying $(\alpha_i / \lambda)^{q^r} = 1$. Since $g(\lambda) = 0$ and $g'(\lambda) \neq 0$, $\alpha = \lambda$ contributes~$1$. Any other root $\alpha$ of $g$ with $(\alpha / \lambda)^{q^r} = 1$ has ratio $\alpha / \lambda$ of exact order $q^j$ ($j \ge 1$): orders $j \in \{1, 2\}$ satisfy $\alpha^{q^2} = \lambda^{q^2}$ and are excluded by $\deg\gcd(g(s), s^{q^2} - \lambda^{q^2}) = 1$; for $j \ge 3$, setting $a = [\F_{\ell^2}(\alpha) : \F_{\ell^2}]$ gives $q^j \mid \ell^{2a} - 1$. Since $q$ is odd and $q \parallel \ell + 1$, we have $v_q(\ell^2 - 1) = v_q(\ell - 1) + v_q(\ell + 1) = 1$, so lifting the exponent gives $j \le v_q(\ell^{2a} - 1) = 1 + v_q(a)$, whence $a \ge q^{j-1} \ge q^2 > \deg g$, impossible. Thus $\mu$ has multiplicity~$1$ in $\overline{F}_r(T)$, a contradiction. (Note also that $v_q(|\F_{\ell^2}^\times|) = 1$ and $\lambda^{q^2} \neq 1$ ensure $\lambda^{q^r} \neq 1$ for all $r \ge 0$, keeping $\mu$ strictly away from $T = 1$ at every level.)
\end{proof}

In computation, when $\ell \ge n$, evaluating $\det(\partial_2)$ at $n$ distinct points in $\F_{\ell^2}$ (since the a priori degree is at most $n - 1$) recovers $g(s)$ and its exact measured degree $\deg g$ even when the top $(n - 1)$-st coefficient vanishes modulo $\ell$. Two independent implementations verify every witness: a sheet-by-sheet Schur elimination holding sheet~$0$ aside, eliminating intermediate sheets $1, \dots, d-1$ up to a nonzero field scalar (detecting any rank drop as global column dependence), and interpolating the final $(n-1) \times (n-1)$ linear pencil by Newton differences; and a direct Gaussian elimination of the full $d(n-1) \times d(n-1)$ matrix at $s = 0, 1, \dots, n-1$ followed by Lagrange interpolation and explicit nonvanishing/nondivisibility checks on all $q - 1$ shifted roots $\lambda \bar{z}^j$ and all $q - 1$ irreducible degree-$q$ binomials $s^q - \lambda^q \bar{z}^j$ ($1 \le j < q$).

\section{All-degree depth separation and positive-winding satellites}\label{sec:satellites}

\subsection{Universal torus identities and depth-two obstructions on the seventeen seeds}\label{subsec:seeds}

\begin{table}[htbp]
\centering\small
\caption{The seventeen seed diagrams of Theorem~\ref{thm:main} (planar diagrams and depth-two vectors printed in Appendix~\ref{app:seeds}). The bracket pair lists the sorted evaluations of the normalized Kauffman bracket at $A = 2$ and $A = 2^{-1}$ modulo $1000003$. Columns $(q=5,\deg_5)$ and $(q=7,\deg_7)$ give the residue key and measured reduced degree $\deg g < q^2$ in Lemma~\ref{lem:res} on the $30$-fold and $42$-fold cyclic covers.}\label{tab:seeds}
\begin{tabular}{@{}lrrrcrcr@{}}
\toprule
Diagram ID & Crossings & \multicolumn{2}{c}{Bracket pair} & $q=5$ & $\deg_5$ & $q=7$ & $\deg_7$ \\
\midrule
\id{18nh_00_c23_v4186} & 23 & 55674 & 822032 & D & 17 & A & 17 \\
\id{18nh_01_c24_v3963} & 24 & 334344 & 574678 & D & 17 & A & 17 \\
\id{18nh_02_c24_v4366} & 24 & 761472 & 825318 & D & 16 & A & 16 \\
\id{18nh_03_c25_v4015} & 25 & 53371 & 67750 & D & 18 & A & 18 \\
\id{18nh_04_c25_v4218} & 25 & 7660 & 733615 & D & 18 & B & 19 \\
\id{18nh_05_c25_v4223} & 25 & 518849 & 901127 & D & 18 & A & 18 \\
\id{18nh_06_c25_v4235} & 25 & 5185 & 159650 & D & 16 & B & 17 \\
\id{18nh_07_c25_v4286} & 25 & 448116 & 573954 & D & 18 & B & 19 \\
\id{18nh_08_c25_v4294} & 25 & 28193 & 393348 & D & 18 & B & 19 \\
\id{18nh_09_c25_v4524} & 25 & 79732 & 369686 & D & 18 & A & 18 \\
\id{18nh_10_c25_v4527} & 25 & 26754 & 100896 & D & 18 & A & 18 \\
\id{ISO_J0268_11} & 24 & 103302 & 355660 & E & 16 & C & 16 \\
\id{19nh_01_c24_v3911} & 24 & 575028 & 613181 & E & 16 & C & 16 \\
\id{19nh_02_c25_v4028} & 25 & 401878 & 408294 & E & 17 & C & 17 \\
\id{19nh_03_c26_v3753} & 26 & 804605 & 854588 & F & 17 & C & 17 \\
\id{19nh_04_c26_v3953} & 26 & 333236 & 886695 & F & 18 & C & 18 \\
\id{19nh_05_c26_v4269} & 26 & 874983 & 947557 & F & 19 & C & 19 \\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{@{}cccccc@{}}
\toprule
Key & $q$ & $\ell$ & $D$ & $\bar{z} \in \F_{\ell^2}$ & $\lambda \in \F_{\ell^2}$ \\
\midrule
A & 7 & 83 & 2 & $(70, 82)$ & $(42, 33)$ \\
B & 7 & 41 & 3 & $(15, 15)$ & $(21, 25)$ \\
C & 7 & 41 & 3 & $(7, 37)$  & $(20, 25)$ \\
D & 5 & 29 & 2 & $(26, 27)$ & $(15, 5)$  \\
E & 5 & 79 & 3 & $(64, 41)$ & $(52, 36)$ \\
F & 5 & 79 & 3 & $(64, 38)$ & $(52, 36)$ \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize Pairs $(a, b)$ denote $a + b\sqrt{D} \in \F_{\ell^2} = \F_\ell[\sqrt{D}]$.}
\end{table}

\begin{proposition}\label{prop:seeds-depth-one}
For each of the seventeen diagrams $J$ in Table~\ref{tab:seeds}:
\begin{enumerate}
\item[(1)] $\Delta_J(t) \Is p(t)^4 = (t^2 - t + 1)^4$ and $A_{\Q}(J) \cong \La / (p^4)$.
\item[(2)] Across the full two-variable character torus of $L_1(p)$ in degree~$6$ and all nontrivial periodic depth-one characters in degrees~$2$ and~$3$, the relative polynomials satisfy the exact identities
\begin{align}
  f_{J,6}(x, y, s) &\Is (s - 1)^8 \qquad \text{in } \Z[x^{\pm 1}, y^{\pm 1}, s^{\pm 1}],\label{eq:univ}\\
  f_{J,2,\chi}(s)  &\Is (s - 1)^2 (s^3 - 1)^2 \qquad (\chi \neq 0 \text{ of order } 3),\label{eq:two}\\
  f_{J,3,\chi}(s)  &\Is (s^2 - 1)^4 \qquad (\chi \neq 0 \text{ of order } 2).\label{eq:three}
\end{align}
Consequently, for every cyclic degree $d \ge 1$ and every finite character $\chi$ of $H_1(\Sigma_d J;\Z)$ of depth at most one with respect to $p$, $f_{J,d,\chi}(s)$ is a nonzero norm over its character field.
\item[(3)] For each $q \in \{5, 7\}$, the integral $p^2$-recurrence vector $u^{(q)} \in \Z^{4(n-1)}$ in Appendix~\ref{app:seeds} defines an integral functional on $A(J)$ killed by $p^2$ whose reduction modulo $q$ has period $6q$, fails period $6$ (hence has exact depth two), and satisfies Lemma~\ref{lem:res} with the residue key and measured degree $\deg_q < q^2$ in Table~\ref{tab:seeds}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), exact Bareiss interpolation of the $(n-1) \times (n-1)$ one-sheet Alexander matrix after removing a power of $t$ and fixing the sign at $1$, gives $\Delta_J(t) = t^8 - 4t^7 + 10t^6 - 16t^5 + 19t^4 - 16t^3 + 10t^2 - 4t + 1 = p(t)^4$, while the first recurrence system ($k = 1$ in~\eqref{eq:row}) has rational nullity two; hence $A_{\Q}(J)$ has a single $p$-primary cyclic block of length four, $A_{\Q}(J) \cong \La / (p^4)$.

For~(2), because $L_1(p) = \im(A(J) \to A_{\Q}(J) / p A_{\Q}(J)) \subset \Q[t]/(p)$ is a finitely generated nonzero torsion-free module over the PID $\cO = \Z[t]/(p)$, it is free of rank one over $\cO$ (and rank two over $\Z$). Choose an integral basis $X, Y$ of the $k = 1$ recurrence~\eqref{eq:row} certified to span the saturated $\Z$-dual $\Hom_{\Z}(L_1(p), \Z)$ by checking that the greatest common divisor of the $2 \times 2$ minors of $[X, Y]$ equals~$1$. Replacing $z^{C_a(j)}$ in~\eqref{eq:fox} ($d = 6$) by the formal monomial $x^{X_a(j)} y^{Y_a(j)}$ over $\Z[x^{\pm 1}, y^{\pm 1}, s^{\pm 1}]$ constructs the universal relative Fox matrix over the entire character torus of $L_1(p)$: any finite character $\chi_0 \colon L_1(p) \to E^\times$ evaluates $(x, y) \mapsto (\xi, \eta) \in (E^\times)^2$, and ring homomorphisms commute with determinants. Eliminating unit Laurent-monomial pivots, clearing row negative exponents, and performing exact Bareiss fraction-free elimination over $\Z[x, y, s]$ (checking each exact division by multiplication) verifies $f_{J,6}(x, y, s) = \pm x^{a_1} y^{a_2} s^{a_3} (s - 1)^8$ on all seventeen diagrams before specialization, proving~\eqref{eq:univ}; for every specialization $(\xi, \eta) \in (E^\times)^2$, $\pm \xi^{a_1} \eta^{a_2} \in E^\times$ is nonzero and $(s - 1)^8 = s^4 g(s) g^\dagger(s)$ with $g(s) = (s - 1)^4 \in \Q[s] \subseteq E[s]$. (For $\chi_0 \neq 0$, dividing by $(s - 1)^2$ in~\eqref{eq:normal} gives surgery order $(s - 1)^6$.)

On $L_1(p) \cong \cO$, $p(t) = 0$ implies $t^3 = -1$ and $t^6 = 1$. Any character $\chi$ of $A(J) / (t^d - 1)A(J)$ of depth at most one vanishes on both $(t^d - 1)L_1(p)$ and $(t^6 - 1)L_1(p)$; in $\Z[t^{\pm 1}]$ the ideal $(t^d - 1, t^6 - 1)$ equals $(t^e - 1)$ where $e = \gcd(d, 6) \in \{1, 2, 3, 6\}$. Thus $\chi$ is the pullback from degree~$e$ of a character $\chi_0$ on $L_1(p) / (t^e - 1)L_1(p)$ with the same character field $E$, and restriction of scalars along $T = s^{d/e}$ gives $f_{J,d,\chi}(T) \Is f_{J,e,\chi_0}^{[d/e]}(T)$. Because $(g g^\dagger)^{[d/e]} \Is g^{[d/e]} (g^{[d/e]})^\dagger$ preserves nonzero norms over $E$, it suffices to check $e \in \{1, 2, 3, 6\}$ (noting that lower periods $e = 2, 3$ cannot be deduced backward from $e = 6$ because root powering is not injective on norm failure). For $e = 1$, $p(1) = 1$ forces $L_1(p) / (t - 1)L_1(p) = 0$, leaving only $\chi_0 = 0$ with $f_{J,1,0}(t) \Is p(t)^4 = t^4 (p(t)^2)(p(t)^2)^\dagger$. For $e = 2$, $t - 1 = t^2 \in \cO^\times$ gives $L_1(p) / (t^2 - 1)L_1(p) \cong \cO / (t + 1)\cO \cong \Z / 3\Z$ (one projective $\F_3$-direction representing both conjugate order-$3$ characters over $\Q(\zeta_3)$); specializing the $2$-periodic reduction modulo $x^2 + x + 1$ on all seventeen seeds verifies~\eqref{eq:two}, which is a norm with $g(s) = (s - 1)(s^3 - 1)$. For $e = 3$, $t^3 - 1 = -2$ on $\cO$ gives $L_1(p) / (t^3 - 1)L_1(p) \cong \cO / 2\cO \cong (\Z / 2\Z)^2$ (three nontrivial order-$2$ characters over $\Q$); specializing all $3 \times 17 = 51$ cases modulo $x + 1$ verifies~\eqref{eq:three}, which is a norm with $g(s) = (s^2 - 1)^2$. Case $e = 6$ is~\eqref{eq:univ}.

For~(3), on each seed $J$ and $q \in \{5, 7\}$, direct substitution checks that $u^{(q)}$ satisfies the exact integer $p^2$-recurrence~\eqref{eq:row}, reduces modulo~$q$ to a $6q$-periodic cocycle that is not $6$-periodic (so it cannot factor through $L_1(p)$, where $t^6 = 1$), and passes Lemma~\ref{lem:res} with the parameters of Table~\ref{tab:seeds}. Notably, on the three $26$-crossing seeds (\id{19nh_03_c26_v3753}, \id{19nh_04_c26_v3953}, \id{19nh_05_c26_v4269}), although the a priori matrix-size bound $n - 1 = 25 = 5^2$ meets the threshold of Lemma~\ref{lem:res} at $q = 5$, the actual reduced determinants at key~F ($\ell = 79 \ge 26$) have measured degrees $17, 18, 19 < 25$. In fact the period is exactly $6q$. All roots of $p$ modulo $q$ have order six, as $q$ is prime to six. If a period $a$ were not divisible by six, $t^a-1$ would be coprime to $p^2$ modulo $q$ and could not annihilate this nonzero character. The only multiples of six dividing $6q$ are $6$ and $6q$.
\end{proof}

To confirm that the seventeen diagrams in Table~\ref{tab:seeds} represent distinct unoriented knot types up to mirror (and do not duplicate any of the $730$ census diagrams), recall Kauffman's state-sum bracket~\cite[pp.~396--400]{Kauffman1987}: at each crossing $(a, b, c, d)$, the $A$-smoothing pairs $(a, b)$ and $(c, d)$ with weight $A$, the $A^{-1}$-smoothing pairs $(a, d)$ and $(b, c)$ with weight $A^{-1}$, each closed loop contributes $\delta = -A^2 - A^{-2}$, and dividing by $\delta$ and multiplying by $(-A^3)^{-w}$ (where the writhe $w$ counts $\epsilon$ in~\eqref{eq:wirtinger} with its displayed sign, positive when $b - d \equiv 1 \pmod{2n}$) produces an isotopy invariant whose unordered pair of values at $A = 2$ and $A = 2^{-1}$ modulo the prime $1000003$ is invariant under mirroring and orientation reversal. All seventeen pairs in Table~\ref{tab:seeds} are distinct from one another and from all $730$ census pairs.

\subsection{Induced Alexander layers and relative orders of satellites}\label{subsec:satellite-proof}

We need the relative order over the character field, including for characters of composite order. For earlier satellite results see Litherland~\cite[Theorem~2]{Litherland1979} on signatures, Borodzik, Conway and Politarczyk~\cite[Theorem~4.19]{BCP} on metabelian Blanchfield forms for prime-power characters, and~\cite[package 02, satellite argument, \S\S2, 4]{MemarzanjanyCerts2026} for the cyclic-cover decomposition in a related family. We give the relative calculation here.

\begin{proposition}\label{prop:satellite-formula}
Let $J \subset S^3$ be any oriented companion knot and $C \subset V = S^1 \times D^2$ an oriented knot pattern of winding number $m \ge 1$ such that $C(U)$ is isotopic to the unknot $U$. Form the zero-framed satellite $K = C(J)$, with deck variables $t$ on $X_{K,\infty}$ and $u$ on $X_{J,\infty}$ related by $u = t^m$.
\begin{enumerate}
\item[(1)] After fixing a lift of the gluing torus there is a $\Z[t^{\pm 1}]$-module isomorphism
\begin{equation}\label{eq:sat-module}
  A(K) \cong \Z[t^{\pm 1}] \otimes_{\Z[u^{\pm 1}]} A(J) = \bigoplus_{r=0}^{m-1} t^r A(J),
\end{equation}
and for any squarefree monic $p_0(u) \in \Z[u]$ with $p_0(0) = \pm 1$ and $p_0(u)^e A_{\Q}(J) = 0$, setting $P(t) = p_0(t^m)$ decomposes $L_i(P)(K) \cong \bigoplus_{r=0}^{m-1} t^r L_i(p_0)(J)$ for every $i \ge 1$.
\item[(2)] For any integer $d \ge 1$, put $g = \gcd(d, m)$, $e = d / g$, and $a = m / g$. The preimage of $X_J$ in $X_{K,d}$ consists of $g$ disjoint copies $X_{J,e}^{(0)}, \dots, X_{J,e}^{(g-1)}$ of $X_{J,e}$. For any finite character $\chi$ of $A(K) / (t^d - 1)A(K)$ with character field $E$, let $\chi_i$ ($0 \le i < g$) be its restriction to $A(J) / (u^e - 1)A(J)$ on the $i$th copy. Whenever $f_{J,e,\chi_i}(s^a) \neq 0$ for all $0 \le i < g$,
\begin{equation}\label{eq:sat}
  f_{K,d,\chi}(s) \Is \prod_{i=0}^{g-1} f_{J,e,\chi_i}(s^a) \qquad \text{in } E[s^{\pm 1}].
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Write $B = V \setminus \operatorname{int}(\nu(C))$ for the pattern exterior, glued to $X_J$ along $T_0 = \partial_+ B = \partial X_J$ so that the solid-torus meridian $\mu_V = \{1\} \times \partial D^2$ matches $\mu_J$ and the solid-torus longitude $\lambda_V = S^1 \times \{1\}$ matches $\lambda_J$. Under the satellite meridional height $h_K \colon H_1(X_K;\Z) \to \Z$ ($\mu_K \mapsto 1$), $\mu_V$ bounds a meridian disk of $V$ pierced algebraically $m$ times by $C$, whereas $\lambda_J$ bounds a Seifert surface in $X_J$ for every $J$; hence $h_K(\mu_J) = m$ and $h_K(\lambda_J) = 0$.

For~(1), because $B$ contains $\mu_K$ with $h_K(\mu_K) = 1$, its preimage $B_\infty \subset X_{K,\infty}$ is connected, whereas $h_K|_{X_J} = m h_J$ implies that the preimage of $X_J$ in $X_{K,\infty}$ consists of $m$ copies $t^r X_{J,\infty}$ ($0 \le r < m$) with $u = t^m$ acting as the companion deck shift, glued along $m$ cylinders $\widetilde{T}_0^{(r)} \cong \mathbb{R} \times S^1_{\lambda_J}$. On each cylinder, the circle generator $\widetilde{\lambda}_J^{(r)}$ bounds a lifted Seifert surface in $t^r X_{J,\infty}$ (mapping to $0 \in H_1(t^r X_{J,\infty};\Z)$), while $\bigoplus_{r=0}^{m-1} H_0(\widetilde{T}_0^{(r)};\Z) \xrightarrow{\sim} \bigoplus_{r=0}^{m-1} H_0(t^r X_{J,\infty};\Z)$ is an isomorphism. The Mayer--Vietoris sequence of $X_{K,\infty}$ therefore splits as
\[
  H_1(X_{K,\infty};\Z) \cong \coker\Bigl(\bigoplus_{r=0}^{m-1} H_1(\widetilde{T}_0^{(r)};\Z) \xrightarrow{\,\iota_B\,} H_1(B_\infty;\Z)\Bigr) \oplus \Bigl(\Z[t^{\pm 1}] \otimes_{\Z[u^{\pm 1}]} A(J)\Bigr).
\]
The restriction of the height map to $B$ is fixed since $H_1(B)$ is generated by $\mu_K$ and $\lambda_V$ (view $B$ as the exterior of the pattern and the complementary core for $J=U$). The first summand depends only on $(B, \partial_+ B, h_K|_B)$; setting $J = U$ (where $A(U) = 0$ and $C(U) = U$ gives $A(C(U)) = 0$) proves that $\iota_B$ is surjective. Hence $\coker(\iota_B) = 0$ for every $J$, establishing~\eqref{eq:sat-module} and the induced decomposition of $L_i(P)$ since $P(t) = p_0(u)$ acts componentwise on $\bigoplus_{r=0}^{m-1} t^r A(J)$. Moreover, for every $x = \iota_B(y) \in H_1(B_\infty;\Z)$, $(\iota_B(y), 0) = (\iota_B(y), -\iota_J(y))$ lies in the Mayer--Vietoris kernel, proving that the inclusion map $H_1(B_\infty;\Z) \to A(K)$ is \emph{identically zero}.

For~(2), under $\langle t^d \rangle$ the $m$ components $t^r X_{J,\infty}$ partition into $g = \gcd(d, m)$ orbits of size $a = m / g$ with stabilizer $\langle t^{\operatorname{lcm}(d,m)} \rangle = \langle u^e \rangle$ ($e = d / g$), yielding $X_{K,d} = B_d \cup_{\bigsqcup_{i=0}^{g-1} T_{0,e}^{(i)}} \bigl(\bigsqcup_{i=0}^{g-1} X_{J,e}^{(i)}\bigr)$ and $A(K) / (t^d - 1)A(K) \cong \bigoplus_{i=0}^{g-1} A(J) / (u^e - 1)A(J)$. Choose the basepoint on $\mu_K \subset \partial_- B \subset B$. Each lifted companion meridian $\widetilde{\mu}_J^{(i)} \subset T_{0,e}^{(i)} \subset B_d$ represents $(\mu_J^{(i)})^e$ of satellite height $m e = a d$; hence in $H_1(B_d;\Z) = \Z\langle \mu_K^d \rangle \oplus H_1(B_\infty;\Z)/(t^d - 1)$ the difference $[\widetilde{\mu}_J^{(i)}] - a[\mu_K^d]$ comes from $H_1(B_\infty;\Z)$, whose image in $A(K)$ vanishes identically. Thus $[\widetilde{\mu}_J^{(i)}] = a[\mu_K^d]$ in $H_1(X_{K,d};\Z)$, so the local system $R_\chi$ ($R = E[s^{\pm 1}]$) acts on $\widetilde{\mu}_J^{(i)}$ purely by $s^a$, and its restriction to $(B_d, \widetilde{\mu}_K)$ and each $T_{0,e}^{(i)}$ is completely independent of $J$ and $\chi$ (agreeing with the $\chi = 0$ system for $J = U$).

Set $\mathcal{K} = E(s)$. Because $a \ge 1$ implies $s^a - 1 \neq 0$ in $\mathcal{K}$, each circle $\widetilde{\mu}_J^{(i)}$ and torus $T_{0,e}^{(i)} \cong \widetilde{\mu}_J^{(i)} \times S^1_{\lambda_J}$ is $\mathcal{K}$-acyclic. When $J = U$, $X_{U,e}^{(i)} \simeq \widetilde{\mu}_U^{(i)}$ and $(X_{C(U),d}, \widetilde{\mu}_{C(U)})$ ($f_{U,d,0} = 1$) are $\mathcal{K}$-acyclic, so Mayer--Vietoris gives $H_*(B_d, \widetilde{\mu}_K; \mathcal{K}) = 0$. Because $E[u_0^{\pm 1}] \hookrightarrow E[s^{\pm 1}]$ ($u_0 \mapsto s^a$) is free of rank~$a$, flatness identifies $H_*(X_{J,e}^{(i)}, \widetilde{\mu}_J^{(i)}; R_\chi) \cong H_*(X_{J,e}, \widetilde{\mu}_J; E[u_0^{\pm 1}]_{\chi_i}) \otimes_{E[u_0^{\pm 1}]} E[s^{\pm 1}]$, which has degree-one torsion of order $f_{J,e,\chi_i}(s^a) \neq 0$. These relative complexes have no other homology. Indeed a knot exterior has a finite two-dimensional spine by collapsing a triangulation along a dual tree rooted at the boundary. The relative complex obtained by the mapping cone of the meridian circle has length two, Euler characteristic zero, and zero $H_0$. Thus torsion $H_1$ forces $H_2$ to have rank zero, and $H_2$ is free as a submodule of a free module over a PID. The same argument applies to the satellite once generic acyclicity is known. Thus every term in the relative Mayer--Vietoris sequences of $(X_{K,d}, \widetilde{\mu}_K)$ and $(X_{C(U),d}, \widetilde{\mu}_{C(U)})$ is $\mathcal{K}$-acyclic. Taking the multiplicative alternating product of torsion orders $\chi_{\ord}(C_\bullet) = \prod_{j \ge 0} (\ord_R H_j(C_\bullet))^{(-1)^{j+1}}$ (which equals $f_{K,d,\chi}(s)$ on $(X_{K,d}, \widetilde{\mu}_K)$ and $1$ on $(X_{C(U),d}, \widetilde{\mu}_{C(U)})$) and dividing the $C(J)$ identity by the $C(U)$ identity cancels $(B_d, \widetilde{\mu}_K)$ and $\bigoplus_i T_{0,e}^{(i)}$ identically, leaving
\[
  f_{K,d,\chi}(s) \Is \prod_{i=0}^{g-1} \frac{\chi_{\ord}(X_{J,e}^{(i)}; R_\chi)}{\chi_{\ord}(\widetilde{\mu}_J^{(i)}; R_\chi)} \Is \prod_{i=0}^{g-1} \chi_{\ord}\bigl(X_{J,e}^{(i)}, \widetilde{\mu}_J^{(i)}; R_\chi\bigr) \Is \prod_{i=0}^{g-1} f_{J,e,\chi_i}(s^a). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:cables}]
By Propositions~\ref{prop:seeds-depth-one}(1) and~\ref{prop:satellite-formula}(1), $A_{\Q}(K) \cong \La / (P^4)$ with $P(t) = p(t^m) = t^{2m} - t^m + 1$, and $L_i(P)(K) = \bigoplus_{r=0}^{m-1} t^r L_i(p)(J)$ for $i = 1, 2$. For Theorem~\ref{thm:main}(1), let $d \ge 1$ and let $\chi$ be any finite character of $H_1(\Sigma_d K;\Z)$ of depth at most one with character field $E$. Each restriction $\chi_i$ ($0 \le i < g$) on $X_{J,e}^{(i)}$ has depth at most one on $J$ and character field $E_i = \Q(\im \chi_i) \subseteq E$. By Proposition~\ref{prop:seeds-depth-one}(2), each $f_{J,e,\chi_i}(u_0)$ is a nonzero norm $h_i(u_0) h_i^\dagger(u_0)$ over $E_i \subseteq E$, so $f_{J,e,\chi_i}(s^a) \neq 0$ and~\eqref{eq:sat} gives $f_{K,d,\chi}(s) \Is \prod_{i=0}^{g-1} h_i(s^a) h_i^\dagger(s^a)$, a norm over $E$. Lemma~\ref{lem:integral-depth-one} yields the integral-reduction consequence.

For Theorem~\ref{thm:main}(2), fix $q \in \{5, 7\}$ and set $d = 6qm$, so $g = \gcd(6qm, m) = m$, $e = 6q$, and $a = 1$. Define $\varphi_K \colon A(K) = \bigoplus_{r=0}^{m-1} t^r A(J) \to \Z$ to equal the depth-two integral functional $\varphi_{J,q}$ of Proposition~\ref{prop:seeds-depth-one}(3) on the $r = 0$ summand $A(J)$ and zero on $t^r A(J)$ for $1 \le r < m$. Because $P(t)^2 = p(u)^2$ kills $\varphi_{J,q}$ on $A(J)$, $\varphi_K$ factors through $L_2(P)(K)$; since $t^{6qm} = u^{6q}$ acts on each summand by $u^{6q}$, $\chi = \varphi_K \bmod q$ is $6qm$-periodic of exact order~$q$, and cannot factor through $L_1(P)(K) = \bigoplus_{r=0}^{m-1} t^r L_1(p)(J)$ because its restriction $\chi_0 = \chi_{J,q}$ fails depth one on $J$. By~\eqref{eq:sat} with $g = m, e = 6q, a = 1$,
\[
  f_{K,6qm,\chi}(s) \Is f_{J,6q,\chi_{J,q}}(s) \cdot \bigl(f_{J,6q,0}(s)\bigr)^{m-1},
\]
where $f_{J,6q,0}(s) \Is \Delta_J^{[6q]}(s) \Is (s - 1)^8$ is a nonzero norm over $\Q$. Raising roots to any power $q^r$ ($r \ge 0$) multiplies $f_{J,6q,\chi_{J,q}}^{[q^r]}(T)$ by $(T - 1)^{8(m-1)}$, which is a norm over $\Q \subset \Q(\zeta_{q^k})$; because $f_{J,6q,\chi_{J,q}}^{[q^r]}(T)$ fails to be a norm over $\Q(\zeta_{q^k})$ by Proposition~\ref{prop:seeds-depth-one}(3) and Lemma~\ref{lem:res}, unique factorization in $\Q(\zeta_{q^k})[T^{\pm 1}]$ ensures that $f_{K,6qm,\chi}^{[q^r]}(T)$ is never a norm over $\Q(\zeta_{q^k})$ for any $r \ge 0, k \ge 1$.

Finally, $P(t) = t^{2m} - t^m + 1$ is monic with $P(0) = 1$, divides $t^{6m} - 1 = (t^{3m} - 1)(t^m + 1)P(t)$ in $\Z[t]$, and is therefore a squarefree product of distinct cyclotomic polynomials $\Phi_c(t)$ with $c \ge 6$ (each root $\xi$ has $\xi^m$ of order six, so $6\mid c$), every one of which satisfies $\Phi_c(t^{-1}) = t^{-\varphi(c)}\Phi_c(t)$. If $M_K = \partial W$ admitted an integral homology circle filling generated in $H_1$ by $\mu_K$ (in particular, if $K$ bounded a locally flat slice disk in an integral homology four-ball), then~\eqref{eq:unique} would force $P_W = P^2 A_{\Q}(K) \subseteq \ker(\varphi_{K,\Q})$, and Proposition~\ref{prop:lift} with $l = 6m$ and $d = 6qm$ would force $f_{K,6qm,\chi}^{[q^r]}$ to be a norm over $\Q(\zeta_q)$ for large~$r$, a contradiction. For Corollary~\ref{cor:cables}, the $(m,1)$-cable pattern winds $m \ge 1$ times around $V$, satisfies $U_{m,1} = U$, and gives $\Delta_{J_{m,1}}(t) \Is (t^{2m} - t^m + 1)^4$ of width $8m$.
\end{proof}

\section{Census verification, characteristic-zero example, and reproducibility}\label{sec:checks}

\subsection{Proof of Theorem~\ref{thm:census} and characteristic-zero illustration}\label{subsec:census-proof}

\begin{table}[htbp]
\centering\small
\caption{Summary of disjoint diagram populations and verified Lemma~\ref{lem:res} witness assignments, counted with repetition across $q = 5$ and $q = 7$.}\label{tab:counts}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Population & $\p$-block lengths & Diagrams & $b_1(\Sigma_6)$ & $q=5$ & $q=7$ \\
\midrule
Baseline \id{old720} & $[2]$ ($452$) or $[4]$ ($6$) & 458 & 2 & 446 & 12 \\
 & $[1, 1]$ & 241 & 4 & 1446 & 1928 \\
 & $[1, 3]$ & 8 & 4 & 8 & 120 \\
 & $[1, 1, 2]$ & 13 & 6 & 13 & 13 \\
First addition \id{add5} & $[1, 1]$ & 5 & 4 & 0 & 40 \\
Further diagrams \id{other5} & $[2, 2]$ ($4$) or $[2, 4]$ ($1$) & 5 & 4 & 130 & 320 \\
\midrule
Census total && 730 && 2043 & 2433 \\
Seed catalogue (Table~\ref{tab:seeds}) & $[4]$ & 17 & 2 & 17 & 17 \\
\midrule
Combined total && 747 && 2060 & 2450 \\
\bottomrule
\end{tabular}
\end{table}
The $4{,}476$ census assignments use $4{,}445$ distinct inputs when keyed by ID, character modulo $q$ in the given arc coordinates, field, root of unity, test root and measured degree. All $31$ repeated uses are at $q=7$, where a single eigendirection can belong to several free lines. The count $4{,}510$ adds $34$ assignments for the separate catalogue. These are counts of checks, not knot types.
\begin{proof}[Proof of Theorem~\ref{thm:census}]
Suppose for contradiction that one of the $730$ census knots $K$ admits an integral homology circle filling $W$ of $M_K$ with $\mu_K$ generating $H_1(W;\Z)$. For every diagram, exact integer rank computation on~\eqref{eq:row} and Bareiss interpolation of $\Delta_K(t)$ verify the primary $\p$-block partition and $b_1(\Sigma_6 K) \in \{2, 4, 6\}$ listed in Table~\ref{tab:counts}, and confirm that the stored integer recurrence basis columns remain linearly independent modulo the certificate prime $q \in \{5, 7\}$, hence generate $H / qH$ ($H = H^1(\Sigma_6 K;\Z)$). We treat the three ranks in turn:
\begin{enumerate}
\item[(1)] \emph{Rank two ($458$ diagrams in \id{old720}: $452$ of shape $[2]$ and $6$ of shape $[4]$).} Here $\operatorname{rank}_{\cO} H = 1$, so Proposition~\ref{prop:eisenstein-lines}(1) forces the unique free $(\cO / q\cO)$-line $H / qH$ itself to be the reduction of $H \cap L[p]$. Scaling a character on $H / qH$ by $\F_q^\times$ acts by $\Gal(\Q(\zeta_q)/\Q)$ on coefficients and preserves normhood, while multiplication by $t$ shifts sheets cyclically and leaves $f_{K,6,\chi}(s)$ unchanged up to units. Hence a single nonzero certified character at $q = 5$ ($446$ diagrams) or $q = 7$ ($12$ diagrams) contradicts Proposition~\ref{prop:lift} via Lemma~\ref{lem:res}.
\item[(2)] \emph{Rank four ($259$ diagrams: $241$ of shape $[1,1]$ and $8$ of shape $[1,3]$ in \id{old720}, $5$ of shape $[1,1]$ in \id{add5}, and $4$ of shape $[2,2]$ plus $1$ of shape $[2,4]$ in \id{other5}).} Using a single fixed prime $q$ per diagram ($q = 7$ on all $259$ diagrams, and independently $q = 5$ on all $254$ diagrams outside \id{add5}), we compute the exact integral Gram matrix of $\Omega|_H$ via Lemma~\ref{lem:heisenberg-cup} (cross-checked entrywise by the unsymmetrized divisor-$6$ formula), divide out its integer content when nonzero, enumerate all isotropic free $(\cO / q\cO)$-lines in $H / qH$ (matching the exact counts $(6,8)$ on $[1,1]$, $(1,15)$ on $[1,3]$, and $(26,64)$ on $[2,2]$ and $[2,4]$ of Proposition~\ref{prop:eisenstein-lines}(2)), and verify a Lemma~\ref{lem:res} certificate on at least one nonzero projective direction on \emph{every} isotropic free line. Because Proposition~\ref{prop:eisenstein-lines}(1) forces at least one isotropic free $(\cO / q\cO)$-line to satisfy Proposition~\ref{prop:lift} at that prime~$q$, no filling $W$ can exist.
\item[(3)] \emph{Rank six ($13$ diagrams in \id{old720}, all of shape $[1,1,2]$).} By Lemma~\ref{lem:milnor} and Proposition~\ref{prop:gap}, $L[p]$ contains the entire two-dimensional rational radical $S \cap pD = \rad(\Omega|_S)$. On each of the $13$ diagrams, the integral Gram matrix on $H$ has rational rank four, and two integral kernel vectors remain linearly independent modulo both $q = 5$ and $q = 7$ (independently cross-checked by computing $p(\ker p^2)$ directly from the $k = 2$ integer system~\eqref{eq:row} and saturating at~$q$), spanning $(H \cap (S \cap pD)) \bmod q$. At both $q = 5$ and $q = 7$, a certified character in that two-dimensional span passes Lemma~\ref{lem:res}, contradicting Proposition~\ref{prop:lift}. \qedhere
\end{enumerate}
\end{proof}

Explicitly, the five diagrams of \id{add5} (expanding \id{old720} to the $725$-ID subtotal, with $3{,}986 + 40 = 4{,}026$ assignments) are \id{17nh_5215906}, \id{19nh_015966242}, \id{19nh_070856112}, \id{19nh_093244848}, and \id{19nh_152254394}. The five distinct diagrams of \id{other5} (bringing the census total to $730$ IDs and $4{,}476$ assignments) are \id{17nh_4549325} (block shape $[2,4]$) and \id{18nh_23354387}, \id{19nh_019331276}, \id{19nh_022773392}, \id{19nh_073690595} (block shape $[2,2]$). The two census IDs absent from Brejevs's exclusion table~\cite{Brejevs2026} (and treated in $B^4$ by Tark~\cite[Theorem~409]{Tark2026}) are \id{18nh_00706780} and \id{18nh_00942727}, both rank-four $[1,1]$ entries inside \id{old720}.

Brejevs~\cite[Example~12, pp.~16--17]{Brejevs2026} already computes both $7$-eigenline polynomials for the next knot. The $5$-eigenvalue quadratic agrees with~\eqref{eq:k15-poly} after the normalization~\eqref{eq:normal} and multiplication by a unit. We give the calculation in our markings and check the stronger all-powers nonnorm conclusion over $\C$ for this character.

\begin{proposition}\label{prop:k15-char0}
Let $K = \id{K15n157903}$ be the fifteen-crossing knot in \id{old720} defined by the planar diagram in Appendix~\ref{app:seeds}. At $q = 7$ ($d = 6$), setting $C_i(j) \equiv 5^j h_i \pmod 7$ with
\[
  h = (0, 6, 6, 2, 1, 2, 2, 0, 6, 6, 1, 6, 2, 6, 4)
\]
defines the mod-$7$ reduction of an integral cocycle in $H^1(\Sigma_6 K;\Z)$ whose twisted polynomial over $\Q(\zeta_7)[s^{\pm 1}]$ equals
\begin{equation}\label{eq:k15-poly}
  f_{K,6,\chi}(s) \Is (s - 1)^4 (49 s^2 - 71 s + 49).
\end{equation}
For every integer $b \ge 1$, $f_{K,6,\chi}^{[b]}(T)$ fails to be a norm even over $\C[T^{\pm 1}]$; hence \id{K15n157903} bounds no locally flat slice disk in any integral homology four-ball.
\end{proposition}

\begin{proof}
Because $5^2 - 5 + 1 = 21 \equiv 0 \pmod 7$, $C_i(j) = 5^j h_i$ satisfies $p(t)C \equiv 0 \pmod 7$, and direct substitution into~\eqref{eq:row} confirms that $C$ is a nonzero mod-$7$ cocycle. Moreover, the $k = 1$ system~\eqref{eq:row} on \id{K15n157903} has nullity~$2$ both over $\Q$ and over $\F_7$, so $H \to H / 7H$ is surjective onto $\F_7$-solutions and $C$ lifts to an integral functional in $H$. Under a hypothetical filling, the cyclic case of Proposition~\ref{prop:gap} gives $H=H\cap L[p]$. Performing exact fraction-free Laurent elimination on~\eqref{eq:fox} with formal character variable $x$ and reducing modulo $\Phi_7(x) = 1 + x + \dots + x^6$ yields~\eqref{eq:k15-poly}.

The discriminant of $49 s^2 - 71 s + 49$ is $71^2 - 4 \cdot 49^2 = 5041 - 9604 = -4563 < 0$, so its two roots $\alpha, \bar{\alpha} = \alpha^{-1} \in \C^\times$ lie on the unit circle $|\alpha| = 1$ with $\alpha + \alpha^{-1} = 71 / 49 \notin \Z$. Because every algebraic-integer root of unity $\zeta$ has $\zeta + \zeta^{-1}$ an algebraic integer, and $\Q \cap \overline{\Z} = \Z$, neither $\alpha$ nor $\alpha^{-1}$ is a root of unity, nor is $\alpha / \alpha^{-1} = \alpha^2$ (else $\alpha$ would be a root of unity). Consequently, for every integer $b \ge 1$, $\alpha^b$ and $\alpha^{-b}$ remain two distinct unit-circle roots ($\tau(\alpha^b) = \overline{\alpha^b}^{-1} = \alpha^b$) occurring with odd multiplicity~$1$ in $f_{K,6,\chi}^{[b]}(T) \Is (T - 1)^4(T - \alpha^b)(T - \alpha^{-b})$, whereas any norm $g(T) g^\dagger(T)$ over $\C[T^{\pm 1}]$ has even multiplicity at every unit-circle root. Proposition~\ref{prop:lift} rules out a filling.
\end{proof}

\subsection{Population accounting and practical offline reproduction}\label{subsec:repro}

In the Dunfield--Gong Version~1 table \id{plausibly_unknown.csv}~\cite{DunfieldGongData2025} ($11{,}679$ rows, SHA-256 \texttt{fc276e07\allowbreak 1ca214d7\allowbreak 5240cbe2\allowbreak e7189522\allowbreak f6307af7\allowbreak f61a23fc\allowbreak d56e2ddd\allowbreak 7af0963d}), $11{,}383$ rows carry smooth slice status~$0$. Among those $11{,}383$ rows, $10{,}250$ carry topological slice flag~$1$ (of which $584 = 469 + 115$ have $b_1(\Sigma_6) \in \{2, 4\}$) and $1{,}133$ carry topological slice flag~$0$ (of which $924 = 594 + 317 + 13$ have $b_1(\Sigma_6) \in \{2, 4, 6\}$, while $209$ have $b_1(\Sigma_6) = 0$); including the $296$ smooth-flag-$(-1)$ rows with topological flag~$0$ gives $1{,}429$ topologically undecided V1 entries in total. Every one of our $730$ census diagrams matches its V1 planar-diagram array literally and lies in the $924$-knot $(b_1(\Sigma_6) > 0)$ undecided V1 subpopulation. We draw no conclusion here from omission of the other $194$ positive-rank rows.

As negative and structural controls, the verification suite also tests:
\begin{enumerate}
\item[(i)] $1{,}190$ control polynomials across selected comparison diagrams at $q \in \{5, 7\}$ (\id{K10a103}, \id{K13n2199}, \id{K14n5634}, and eight $\Delta = p^4$ cyclic-$[4]$ controls \id{K13n1191}, \id{K13n1194}, \id{K13n1196}, \id{K13n1198}, \id{K14n4479}, \id{K14n4482}, \id{K14n16105}, \id{K14n17618}), producing $0$ Lemma~\ref{lem:res} hits;
\item[(ii)] four rank-four $[1,1]$ partial controls (\id{16n108880}, \id{18nh_11255624}, \id{19ah_01256687}, \id{K11n73}) that exhibit genuine Lemma~\ref{lem:res} hits on individual directions ($3$ to $14$ directions) while leaving $2$ to $5$ unobstructed isotropic free lines at both $q = 5$ and $q = 7$, confirming why all isotropic free lines must be covered in rank four;
\item[(iii)] five rank and ribbon checks (\id{18nh_00000601}, \id{19nh_000889975}, \id{K6a3}, \id{K8a4} of sixfold rank~$0$, and \id{K8n1} of sixfold rank~$2$ with explicit ribbon cancellation replay); and
\item[(iv)] ten deliberate certificate mutations (corrupting $\lambda$, deleting an isotropic-line witness, perturbing a basis entry, zeroing a depth-three separator, moving outside the rank-six radical, breaking $q \parallel \ell + 1$, shifting $\deg g$, setting $\bar{z} = 1$, corrupting a PD crossing, and replacing $d = 30$ by $d = 6$), all ten of which are rejected.
\end{enumerate}
These controls describe the development runs and are not inputs to either theorem. At $q=5$ the control field used $(\ell,D,\bar z)=(29,2,(26,27))$, and at $q=7$ it used $(41,3,(39,1))$. On the eight cyclic controls only four non-period-six projective directions were sampled per prime. Surviving lines refer only to these finite tests.

\emph{Standalone reproduction procedure.} Every claim in Theorem~\ref{thm:main}, Proposition~\ref{prop:k8n1-counterexample}, and Proposition~\ref{prop:k15-char0} can be reproduced directly from Appendix~\ref{app:seeds} and Table~\ref{tab:seeds} (and Theorem~\ref{thm:census} from the CC0 V1 CSV~\cite{DunfieldGongData2025}) using standard exact-arithmetic libraries in Python~3 (with \texttt{python-flint} or SymPy for three-variable polynomial division) and C++17:
\begin{enumerate}
\item[(1)] Parse each planar diagram into the $n$ triples $(o, u, v)$ of~\eqref{eq:wirtinger}, verifying single-component succession and $n + 2$ rotation-system faces. Omit the last crossing row and arc~$0$ in Fox determinants while retaining all $n$ crossings in~\eqref{eq:row}.
\item[(2)] Solve~\eqref{eq:row} over $\Z$ by unimodular reduction for successive $k$ until the nullity stabilizes, interpolate the $1$-sheet minor at $t = 0, \dots, n-1$ in the Newton basis to confirm $\Delta_K(t)$ and the block partition $(e_1, \dots, e_s)$, and check that the integral basis vectors remain independent modulo~$q$. Do not require that all modular solutions lift.
\item[(3)] On the seventeen seeds, verify~\eqref{eq:univ}--\eqref{eq:three} by fraction-free Laurent elimination on~\eqref{eq:fox}, expand $u^{(5)}, u^{(7)}$ from Appendix~\ref{app:seeds} to length $30$ and $42$ via $p(t)^2 = t^4 - 2t^3 + 3t^2 - 2t + 1 = 0$, confirm non-period-$6$ mod-$q$ cocycle closure, interpolate $\det(\partial_2)$ over $\F_{\ell^2} = \F_\ell[\sqrt{D}]$ at $s = 0, \dots, n-1$, and verify every condition of~\eqref{eq:res-conds} and $\deg g = \deg_q < q^2$ in Table~\ref{tab:seeds}.
\item[(4)] Use Appendix~\ref{app:ids} to select the census records. Compute the cup matrix by Lemma~\ref{lem:heisenberg-cup} and normalize a nonzero matrix by its content. At rank two search the full reduced lattice, at rank four every required free isotropic line, and at rank six the reduction of the saturated integral radical. At rank four one can enumerate spans of $v,tv$ of dimension two with zero pairing, removing duplicate spans. Include every projective direction in each span, even single eigenvectors. At rank two use the indicated prime, at rank four use seven and also five outside \id{add5}, and at rank six use both.
\item[(5)] For each required space and prime search nonzero directions up to $\F_q^\times$, primes $n\le\ell\le409$ with $q\parallel\ell+1$, and a quadratic extension using the smallest positive nonsquare $D$ modulo $\ell$. Try all primitive $q$th roots $\bar z$ and all norm-one $\lambda$ in that field. Compute the minor and test Lemma~\ref{lem:res} as in step (3). Stop on the first success for the space. The field model is immaterial by isomorphism, and scaling the character can be offset by changing $\bar z$. The bound 409 suffices for this list only. The procedure recovers the conclusions and the number of spaces in Table~\ref{tab:counts}. Different witness choices can change the number of repeated inputs.
\end{enumerate}

\appendix
\section{Planar diagrams and seed certificates}\label{app:seeds}

To make Theorem~\ref{thm:main}, Proposition~\ref{prop:k8n1-counterexample}, and Proposition~\ref{prop:k15-char0} completely self-contained in the printed text, we record the literal planar-diagram arrays and integral depth-two cocycle vectors for all seventeen seeds of Table~\ref{tab:seeds}, followed by \id{K8n1} and \id{K15n157903}. For each $n$-crossing seed $J$, sorting the $n$ incoming underpass labels (first entries of the four-tuples) indexes arcs $0, 1, \dots, n-1$. Each vector $u^{(q)} \in \Z^{4(n-1)}$ ($q \in \{5, 7\}$) is printed as $n - 1$ four-tuples $[C_r(0), C_r(1), C_r(2), C_r(3)]$ for $r = 1, \dots, n-1$ (with $C_0 \equiv 0$), extended to all $j \in \Z$ by $C_r(j) = 2 C_r(j-1) - 3 C_r(j-2) + 2 C_r(j-3) - C_r(j-4)$ ($p(t)^2 C = 0$). On ten seeds a single common integral vector $u^{(5)} = u^{(7)}$ certifies both $q = 5$ ($d = 30$) and $q = 7$ ($d = 42$).

\begingroup\raggedright
\begin{enumerate}
\item[(1)] \id{18nh_00_c23_v4186} ($n=23$):
  {\footnotesize\ttfamily
  [[11,27,12,26], [27,32,28,33], [8,14,9,13], [33,13,34,12], [4,35,5,36], [36,5,37,6], [14,38,15,37], [6,15,7,16], [38,8,39,7], [39,28,40,29], [29,17,30,16], [17,40,18,41], [41,18,42,19], [19,31,20,30], [31,42,32,43], [43,23,44,22], [1,20,2,21], [21,2,22,3], [23,45,24,44], [45,25,0,24], [3,0,4,1], [25,11,26,10], [34,9,35,10]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [1,1,0,0], [0,0,0,1], [1,1,0,0], [1,0,-1,0], [0,0,0,1], [0,1,1,1], [0,0,0,1], [0,0,0,1], [-1,-1,0,1], [0,0,0,1], [1,1,0,0], [1,1,0,0], [0,0,0,1], [1,1,0,0], [1,0,-1,0], [1,0,-1,0], [1,1,0,0], [1,1,0,0], [1,1,0,0], [0,1,1,1], [1,0,0,1]\par}

\item[(2)] \id{18nh_01_c24_v3963} ($n=24$):
  {\footnotesize\ttfamily
  [[28,37,29,38], [38,24,39,23], [40,8,41,7], [21,5,22,4], [24,29,25,30], [31,7,32,6], [39,30,40,31], [32,41,33,42], [8,34,9,33], [42,9,43,10], [34,25,35,26], [26,12,27,11], [12,35,13,36], [36,13,37,14], [14,28,15,27], [1,16,2,17], [17,2,18,3], [19,47,20,46], [47,21,0,20], [3,0,4,1], [5,45,6,44], [10,43,11,44], [45,19,46,18], [15,23,16,22]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [1,1,0,0], [0,0,0,1], [-1,0,1,2], [0,0,0,1], [1,1,0,0], [1,1,0,0], [0,0,0,1], [-1,-1,0,1], [0,0,0,1], [0,1,1,1], [0,1,1,1], [1,1,0,0], [0,1,1,1], [1,1,0,0], [0,1,1,1], [0,1,1,1], [0,0,0,1], [-1,0,1,2], [0,0,0,1], [0,0,0,1], [0,1,1,1], [1,0,0,1]\par}

\item[(3)] \id{18nh_02_c24_v4366} ($n=24$):
  {\footnotesize\ttfamily
  [[2,35,3,36], [14,4,15,3], [4,16,5,15], [16,21,17,22], [22,43,23,44], [44,6,45,5], [23,7,24,6], [45,37,46,36], [39,24,40,25], [25,40,26,41], [7,27,8,26], [41,8,42,9], [27,43,28,42], [28,17,29,18], [18,10,19,9], [10,29,11,30], [30,11,31,12], [12,20,13,19], [20,31,21,32], [32,14,33,13], [0,33,1,34], [34,1,35,2], [37,47,38,46], [47,39,0,38]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [0,1,1,1], [1,1,0,0], [1,0,-1,0], [1,1,0,0], [1,1,0,0], [0,0,0,1], [0,0,0,1], [1,1,0,0], [0,0,0,1], [0,0,0,1], [0,1,1,1], [0,0,0,1], [0,0,0,1], [0,0,0,1], [1,0,-1,0], [0,0,0,1], [-1,-1,0,1], [0,0,0,1], [1,1,0,0], [0,0,0,1], [0,1,1,1], [1,0,0,1]\par}

\item[(4)] \id{18nh_03_c25_v4015} ($n=25$):
  {\footnotesize\ttfamily
  [[22,33,23,34], [16,2,17,1], [2,18,3,17], [18,23,19,24], [25,40,26,41], [39,5,40,4], [24,4,25,3], [27,36,28,37], [5,29,6,28], [37,6,38,7], [29,39,30,38], [30,19,31,20], [20,8,21,7], [8,31,9,32], [32,9,33,10], [10,22,11,21], [46,41,47,42], [12,48,13,47], [49,15,0,14], [48,44,49,43], [42,13,43,14], [15,44,16,45], [45,1,46,0], [34,12,35,11], [35,26,36,27]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [0,-1,-1,0], [-1,-2,-1,1], [0,-1,-1,0], [0,-1,-1,0], [-1,0,0,0], [0,-1,-1,0], [-1,-1,0,1], [-1,-1,0,1], [0,-1,-1,0], [-1,-1,0,1], [0,0,0,0], [0,0,0,0], [-1,-1,0,1], [-1,-1,0,1], [-1,-1,0,1], [-1,-2,-1,1], [-1,-1,0,1], [0,-1,-1,0], [-1,-1,0,1], [0,0,0,0], [1,1,0,0], [1,0,0,1], [1,1,0,0], [1,1,0,0]\par}

\item[(5)] \id{18nh_04_c25_v4218} ($n=25$):
  {\footnotesize\ttfamily
  [[6,26,7,25], [40,7,41,8], [26,42,27,41], [27,16,28,17], [17,9,18,8], [9,28,10,29], [29,10,30,11], [11,19,12,18], [19,30,20,31], [31,15,32,14], [34,4,35,3], [12,2,13,1], [2,14,3,13], [15,20,16,21], [42,6,43,5], [23,5,24,4], [32,21,33,22], [22,33,23,34], [35,49,36,48], [49,37,0,36], [45,38,46,39], [39,46,40,47], [47,1,48,0], [37,44,38,45], [24,43,25,44]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [0,-1,-1,0], [-1,-2,-1,1], [0,-1,-1,0], [0,-1,-1,0], [-1,-1,0,1], [-1,-1,0,1], [0,-1,-1,0], [-1,-1,0,1], [-2,-2,0,2], [-1,0,1,1], [-1,-1,0,1], [-1,-1,0,1], [-1,-1,0,1], [-1,-2,-1,1], [-2,-2,0,2], [-1,-2,-1,1], [-1,-1,0,1], [0,0,0,1], [-1,0,0,0], [0,-1,-1,0], [-1,-1,0,1], [0,0,0,0], [1,1,0,0], [1,0,0,1]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [1,-1,-2,-1], [0,-3,-3,0], [1,-1,-2,-1], [1,-1,-2,-1], [-1,-2,-1,1], [-1,-2,-1,1], [1,-1,-2,-1], [-1,-2,-1,1], [-2,-4,-2,2], [-2,-1,1,2], [-1,-2,-1,1], [-1,-2,-1,1], [-1,-2,-1,1], [0,-3,-3,0], [-2,-4,-2,2], [0,-3,-3,0], [-1,-2,-1,1], [0,0,-1,0], [-2,0,0,-1], [1,-1,-2,-1], [-1,-2,-1,1], [0,0,0,0], [1,2,0,-1], [2,0,-1,1]\par}

\item[(6)] \id{18nh_05_c25_v4223} ($n=25$):
  {\footnotesize\ttfamily
  [[13,29,14,28], [29,34,30,35], [10,16,11,15], [35,15,36,14], [6,37,7,38], [38,7,39,8], [16,40,17,39], [8,17,9,18], [40,10,41,9], [41,30,42,31], [31,19,32,18], [19,42,20,43], [43,20,44,21], [21,33,22,32], [33,44,34,45], [45,23,46,22], [46,2,47,1], [2,23,3,24], [25,4,26,5], [3,49,4,48], [24,48,25,47], [49,27,0,26], [5,0,6,1], [27,13,28,12], [36,11,37,12]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [1,0,0,1], [1,1,0,0], [0,0,0,1], [1,1,0,0], [1,0,-1,0], [0,0,0,1], [0,1,1,1], [0,0,0,1], [0,0,0,1], [1,0,0,2], [0,0,0,1], [1,1,0,0], [1,1,0,0], [0,0,0,1], [1,1,0,0], [1,0,-1,0], [1,0,-1,0], [1,1,0,0], [1,1,0,0], [1,1,0,0], [0,1,1,1], [1,1,0,0], [1,0,0,1]\par}

\item[(7)] \id{18nh_06_c25_v4235} ($n=25$):
  {\footnotesize\ttfamily
  [[30,35,31,36], [37,10,38,11], [9,21,10,20], [36,20,37,19], [4,11,5,12], [5,38,6,39], [39,6,40,7], [21,41,22,40], [7,22,8,23], [41,9,42,8], [42,31,43,32], [32,24,33,23], [24,43,25,44], [44,25,45,26], [26,34,27,33], [34,45,35,46], [46,30,47,29], [47,17,48,16], [27,13,28,12], [13,29,14,28], [1,14,2,15], [15,2,16,3], [17,49,18,48], [49,19,0,18], [3,0,4,1]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [1,1,-1,-1], [-2,1,1,-1], [-2,0,0,-1], [-1,0,-1,-2], [-2,0,0,-1], [-1,1,0,-2], [-1,0,-1,-2], [1,-1,-2,-1], [-1,0,-1,-2], [-2,-1,-1,-1], [-1,0,-1,-2], [-1,0,-1,-2], [-2,0,0,-1], [-2,0,0,-1], [-1,0,-1,-2], [-2,0,0,-1], [-1,1,0,-2], [-1,1,0,-2], [-2,0,0,-1], [-2,0,0,-1], [-2,0,0,-1], [-2,-1,-1,-1], [-3,-1,0,0], [1,1,-1,-1]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [0,2,-1,-3], [-5,0,2,-1], [-4,-1,0,-2], [-2,0,-1,-4], [-4,-1,0,-2], [-3,1,1,-3], [-2,0,-1,-4], [3,0,-3,-3], [-2,0,-1,-4], [-3,-2,-2,-3], [-2,0,-1,-4], [-2,0,-1,-4], [-4,-1,0,-2], [-4,-1,0,-2], [-2,0,-1,-4], [-4,-1,0,-2], [-3,1,1,-3], [-3,1,1,-3], [-4,-1,0,-2], [-4,-1,0,-2], [-4,-1,0,-2], [-3,-2,-2,-3], [-5,-3,-1,-1], [0,2,-1,-3]\par}

\item[(8)] \id{18nh_07_c25_v4286} ($n=25$):
  {\footnotesize\ttfamily
  [[17,8,18,9], [9,18,10,19], [31,11,32,10], [19,32,20,33], [11,21,12,20], [12,1,13,2], [2,34,3,33], [34,13,35,14], [14,35,15,36], [36,4,37,3], [4,15,5,16], [16,38,17,37], [38,24,39,23], [24,40,25,39], [40,5,41,6], [7,22,8,23], [6,26,7,25], [46,42,47,41], [26,47,27,48], [49,28,0,29], [48,43,49,44], [42,28,43,27], [29,45,30,44], [45,0,46,1], [21,31,22,30]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [1,1,0,-1], [0,0,0,0], [0,1,1,0], [0,1,1,0], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,0,-1,-1], [0,0,0,0], [1,1,0,-1], [0,0,0,0], [0,1,1,0], [1,1,0,-1], [1,1,1,1], [1,1,0,-1], [1,0,-1,-1], [1,1,0,-1], [1,1,0,-1], [0,0,0,0], [0,0,0,0], [0,0,0,1], [-1,0,0,0], [0,0,0,1], [0,0,0,1]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [2,1,-1,-2], [0,0,0,0], [1,2,1,-1], [1,2,1,-1], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,-1,-2,-1], [0,0,0,0], [2,1,-1,-2], [0,0,0,0], [1,2,1,-1], [2,1,-1,-2], [2,2,2,1], [2,1,-1,-2], [1,-1,-2,-1], [2,1,-1,-2], [2,1,-1,-2], [0,0,0,0], [0,0,0,0], [0,0,1,3], [-1,0,0,1], [0,0,1,3], [0,0,1,3]\par}

\item[(9)] \id{18nh_08_c25_v4294} ($n=25$):
  {\footnotesize\ttfamily
  [[10,19,11,20], [32,12,33,11], [20,33,21,34], [12,22,13,21], [13,2,14,3], [3,35,4,34], [35,14,36,15], [15,36,16,37], [37,5,38,4], [5,16,6,17], [17,39,18,38], [39,25,40,24], [25,41,26,40], [41,6,42,7], [8,23,9,24], [7,27,8,26], [18,9,19,10], [46,44,47,43], [27,48,28,49], [49,28,0,29], [42,2,43,1], [44,30,45,29], [30,46,31,45], [47,0,48,1], [22,32,23,31]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [1,1,0,-1], [0,0,0,0], [0,1,1,0], [0,1,1,0], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,0,-1,-1], [0,0,0,0], [1,1,0,-1], [0,0,0,0], [0,1,1,0], [1,1,0,-1], [2,1,0,0], [1,1,0,-1], [1,0,-1,-1], [1,1,0,-1], [1,1,0,-1], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,1,0,0], [1,0,0,1], [1,1,0,0]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [2,1,-1,-2], [0,0,0,0], [1,2,1,-1], [1,2,1,-1], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,-1,-2,-1], [0,0,0,0], [2,1,-1,-2], [0,0,0,0], [1,2,1,-1], [2,1,-1,-2], [4,2,0,-1], [2,1,-1,-2], [1,-1,-2,-1], [2,1,-1,-2], [2,1,-1,-2], [0,0,0,0], [0,0,0,0], [0,0,0,0], [2,2,1,1], [2,1,1,1], [2,2,1,1]\par}

\item[(10)] \id{18nh_09_c25_v4524} ($n=25$):
  {\footnotesize\ttfamily
  [[36,18,37,17], [6,37,7,38], [38,7,39,8], [18,40,19,39], [8,19,9,20], [40,10,41,9], [41,30,42,31], [31,21,32,20], [21,42,22,43], [43,22,44,23], [23,33,24,32], [33,44,34,45], [45,25,46,24], [25,29,26,28], [29,34,30,35], [35,10,36,11], [11,27,12,26], [46,2,47,1], [2,13,3,14], [16,3,17,4], [49,4,0,5], [14,48,15,47], [48,16,49,15], [5,0,6,1], [27,13,28,12]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,-1,0], [0,1,0,-1], [0,0,-1,-1], [0,1,0,-1], [0,0,-1,-1], [1,0,-2,-1], [0,0,-1,-1], [-1,0,0,0], [0,0,-1,-1], [0,0,-1,-1], [-1,0,0,0], [0,1,0,-1], [0,1,0,-1], [0,0,-1,-1], [0,1,0,-1], [0,1,0,-1], [1,1,-1,-2], [0,1,0,-1], [0,1,0,-1], [0,1,0,-1], [-1,0,0,0], [0,1,0,-1], [1,0,-1,0], [1,1,-1,-2]\par}

\item[(11)] \id{18nh_10_c25_v4527} ($n=25$):
  {\footnotesize\ttfamily
  [[36,18,37,17], [6,37,7,38], [38,7,39,8], [18,40,19,39], [8,19,9,20], [40,10,41,9], [41,30,42,31], [31,21,32,20], [21,42,22,43], [43,22,44,23], [23,33,24,32], [33,44,34,45], [45,25,46,24], [25,29,26,28], [29,34,30,35], [35,10,36,11], [11,27,12,26], [46,2,47,1], [3,14,4,15], [15,4,16,5], [2,48,3,47], [13,49,14,48], [49,17,0,16], [5,0,6,1], [27,13,28,12]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,-1,0], [1,0,0,1], [1,1,0,0], [0,0,0,1], [1,1,0,0], [0,0,0,1], [1,0,0,2], [0,0,0,1], [0,1,1,1], [0,0,0,1], [0,0,0,1], [0,1,1,1], [1,1,0,0], [1,1,0,0], [0,0,0,1], [1,1,0,0], [1,1,0,0], [1,0,-1,0], [1,1,0,0], [1,1,0,0], [1,1,0,0], [0,1,1,1], [1,1,0,0], [1,0,0,1]\par}

\item[(12)] \id{ISO_J0268_11} ($n=24$):
  {\footnotesize\ttfamily
  [[37,47,38,46], [0,40,1,39], [8,2,9,1], [10,47,11,0], [40,11,41,12], [2,31,3,32], [43,32,44,33], [22,4,23,3], [33,44,34,45], [23,35,24,34], [35,25,36,24], [38,10,39,9], [4,26,5,25], [12,5,13,6], [6,13,7,14], [14,7,15,8], [28,16,29,15], [41,37,42,36], [26,19,27,20], [20,27,21,28], [16,30,17,29], [30,18,31,17], [18,21,19,22], [45,42,46,43]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [0,0,0,0], [0,0,0,0], [0,1,1,0], [0,1,1,0], [1,1,0,-1], [0,1,1,0], [0,1,1,0], [0,1,1,0], [0,0,1,1], [2,1,0,0], [0,1,1,0], [1,1,0,-1], [1,1,0,-1], [1,0,0,0], [-1,0,1,0], [0,0,0,0], [1,1,0,-1], [1,1,0,-1], [1,0,-1,-1], [0,0,0,0], [1,1,0,-1], [1,1,0,-1], [0,1,1,0]\par}

\item[(13)] \id{19nh_01_c24_v3911} ($n=24$):
  {\footnotesize\ttfamily
  [[31,38,32,39], [39,32,40,33], [33,40,34,41], [23,35,24,34], [41,5,42,4], [5,24,6,25], [25,43,26,42], [6,17,7,18], [18,7,19,8], [8,44,9,43], [44,10,45,9], [45,29,46,28], [11,15,12,14], [16,19,17,20], [21,13,22,12], [37,11,38,10], [20,35,21,36], [13,23,14,22], [36,15,37,16], [1,26,2,27], [27,2,28,3], [29,47,30,46], [47,31,0,30], [3,0,4,1]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [1,1,0,0], [1,1,0,0], [0,1,1,1], [0,1,1,1], [0,1,1,1], [0,1,1,1], [0,0,0,1], [1,1,0,0], [0,1,1,1], [0,1,1,1], [1,1,0,0], [0,0,0,1], [-1,-1,0,1], [0,0,0,1], [0,0,0,1], [0,0,0,1], [1,1,0,0], [0,0,0,1], [0,0,0,1], [0,1,1,1], [0,1,1,1], [1,0,0,1]\par}

\item[(14)] \id{19nh_02_c25_v4028} ($n=25$):
  {\footnotesize\ttfamily
  [[22,39,23,40], [40,23,41,24], [24,18,25,17], [26,38,27,37], [38,41,39,42], [42,9,43,10], [10,28,11,27], [43,29,44,28], [29,45,30,44], [11,30,12,31], [5,12,6,13], [13,6,14,7], [7,14,8,15], [45,9,46,8], [15,21,16,20], [21,46,22,47], [47,17,48,16], [3,32,4,33], [33,4,34,5], [2,0,3,49], [0,36,1,35], [18,26,19,25], [19,49,20,48], [31,34,32,35], [36,2,37,1]]\par}
  Common $u^{(5)}=u^{(7)}$: {\footnotesize\ttfamily [1,0,0,0], [0,0,0,-1], [0,0,0,0], [0,0,0,0], [0,0,0,0], [1,0,-1,-1], [0,0,0,0], [0,0,0,0], [0,-1,-1,0], [0,-1,-1,0], [-1,-1,0,1], [-1,-1,0,1], [0,-1,-1,0], [0,-1,-1,0], [0,-1,-1,0], [0,-1,-1,0], [-1,-1,-1,-1], [0,-1,-1,-1], [0,-1,-1,0], [0,0,0,0], [-1,-1,0,1], [0,-1,-1,0], [0,-1,-1,0], [-1,-1,0,1]\par}

\item[(15)] \id{19nh_03_c26_v3753} ($n=26$):
  {\footnotesize\ttfamily
  [[41,51,42,50], [0,44,1,43], [8,2,9,1], [10,51,11,0], [44,11,45,12], [2,35,3,36], [47,36,48,37], [26,4,27,3], [37,48,38,49], [27,39,28,38], [39,29,40,28], [42,10,43,9], [4,30,5,29], [12,5,13,6], [6,13,7,14], [14,7,15,8], [32,16,33,15], [45,41,46,40], [23,17,24,16], [30,21,31,22], [22,31,23,32], [17,25,18,24], [18,34,19,33], [34,20,35,19], [20,25,21,26], [49,46,50,47]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [0,0,0,0], [0,0,0,0], [-1,0,1,1], [-1,0,1,1], [0,1,1,0], [-1,0,1,1], [-1,0,1,1], [-1,0,1,1], [-1,0,1,1], [2,1,0,0], [1,3,2,0], [-1,0,1,1], [-1,0,1,1], [0,1,1,0], [0,1,1,0], [3,2,0,-1], [1,-1,-1,0], [0,0,0,0], [0,1,1,0], [0,1,1,0], [1,1,0,-1], [0,0,0,0], [0,1,1,0], [0,1,1,0], [-1,0,1,1]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [0,0,0,0], [0,0,0,0], [-1,0,1,1], [-1,0,1,1], [0,1,1,0], [-1,0,1,1], [-1,0,1,1], [-1,0,1,1], [-1,0,1,1], [1,0,0,1], [1,2,1,0], [-1,0,1,1], [-1,0,1,1], [0,1,1,0], [0,1,1,0], [2,1,0,0], [0,-1,0,1], [0,0,0,0], [0,1,1,0], [0,1,1,0], [1,1,0,-1], [0,0,0,0], [0,1,1,0], [0,1,1,0], [-1,0,1,1]\par}

\item[(16)] \id{19nh_04_c26_v3953} ($n=26$):
  {\footnotesize\ttfamily
  [[22,14,23,13], [14,24,15,23], [38,15,39,16], [32,39,33,40], [40,33,41,34], [34,41,35,42], [24,36,25,35], [42,6,43,5], [6,25,7,26], [26,44,27,43], [7,18,8,19], [19,8,20,9], [9,45,10,44], [45,11,46,10], [46,28,47,27], [11,17,12,16], [17,20,18,21], [21,36,22,37], [37,13,38,12], [48,0,49,51], [1,28,2,29], [29,2,30,3], [4,48,5,47], [30,50,31,49], [50,32,51,31], [3,0,4,1]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [-1,0,1,0], [0,-1,0,1], [0,-1,0,1], [0,-1,0,1], [1,0,0,0], [1,0,0,0], [1,0,0,0], [1,0,0,0], [0,0,1,1], [0,-1,0,1], [1,0,0,0], [1,0,0,0], [0,-1,0,1], [0,0,1,1], [0,1,1,0], [0,0,1,1], [0,0,1,1], [0,0,1,1], [1,1,1,0], [0,0,1,1], [0,0,1,1], [1,0,0,0], [1,0,0,0], [0,-1,0,1], [-1,0,1,0]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [1,0,0,1], [1,1,0,0], [1,1,0,0], [1,1,0,0], [0,1,1,1], [0,1,1,1], [0,1,1,1], [0,1,1,1], [0,0,0,1], [1,1,0,0], [0,1,1,1], [0,1,1,1], [1,1,0,0], [0,0,0,1], [-1,-1,0,1], [0,0,0,1], [0,0,0,1], [0,0,0,1], [-1,0,1,2], [0,0,0,1], [0,0,0,1], [0,1,1,1], [0,1,1,1], [1,1,0,0], [1,0,0,1]\par}

\item[(17)] \id{19nh_05_c26_v4269} ($n=26$):
  {\footnotesize\ttfamily
  [[48,7,49,8], [5,1,6,0], [51,5,0,4], [14,44,15,43], [18,48,19,47], [45,17,46,16], [35,45,36,44], [13,2,14,3], [1,7,2,6], [15,36,16,37], [3,12,4,13], [42,23,43,24], [11,22,12,23], [28,42,29,41], [27,21,28,20], [19,27,20,26], [17,35,18,34], [40,26,41,25], [32,39,33,40], [38,31,39,32], [30,37,31,38], [24,30,25,29], [50,9,51,10], [8,49,9,50], [21,10,22,11], [33,46,34,47]]\par}
  $u^{(5)}$: {\footnotesize\ttfamily [0,0,-1,-1], [-1,0,0,0], [0,0,0,1], [-1,0,0,0], [-1,-1,-1,0], [0,-1,-2,-1], [-1,-1,-1,0], [0,0,-1,-1], [0,-1,-2,-1], [-1,-1,-1,0], [-1,-1,-1,0], [0,0,-1,-1], [-1,-1,-1,0], [-1,-1,-1,0], [-1,0,0,0], [-1,0,0,0], [-1,0,0,0], [-1,-1,-1,0], [-1,0,0,0], [-1,0,0,0], [0,0,-1,-1], [0,0,-1,-1], [0,0,-1,-1], [0,0,0,0], [1,1,0,0]\par}
  $u^{(7)}$: {\footnotesize\ttfamily [-1,0,1,0], [-1,-1,0,0], [-1,0,0,-1], [-1,-1,0,0], [0,0,0,-1], [0,1,1,-1], [0,0,0,-1], [-1,0,1,0], [0,1,1,-1], [0,0,0,-1], [0,0,0,-1], [-1,0,1,0], [0,0,0,-1], [0,0,0,-1], [-1,-1,0,0], [-1,-1,0,0], [-1,-1,0,0], [0,0,0,-1], [-1,-1,0,0], [-1,-1,0,0], [-1,0,1,0], [-1,0,1,0], [-1,0,1,0], [0,0,0,0], [-2,0,1,0]\par}
\end{enumerate}

\medskip\noindent\textbf{Additional diagrams cited in text.}
\begin{itemize}
\item Ribbon counterexample \id{K8n1} (Proposition~\ref{prop:k8n1-counterexample}, $n=8$):
  {\footnotesize\ttfamily
  [[4,2,5,1], [2,8,3,7], [8,4,9,3], [5,12,6,13], [11,6,12,7], [9,14,10,15], [15,10,16,11], [13,16,14,1]]\par}
\item Characteristic-zero example \id{K15n157903} (Proposition~\ref{prop:k15-char0}, $n=15$):
  {\footnotesize\ttfamily
  [[6,2,7,1], [2,14,3,13], [14,4,15,3], [4,18,5,17], [18,6,19,5], [7,24,8,25], [25,8,26,9], [9,21,10,20], [21,11,22,10], [11,26,12,27], [23,12,24,13], [28,15,29,16], [16,29,17,30], [30,19,1,20], [27,23,28,22]]\par}
\end{itemize}
\endgroup

\section{Census record numbers}\label{app:ids}
Read \id{plausibly_unknown.csv} in the V1 order with the digest in Section~\ref{subsec:repro}. Count CSV records from one, excluding the header. Ranges include both endpoints. The first list defines \id{old720}. The following two lists are disjoint additions. For the rank-two cases in the first list use $q=5$ except on the twelve records specified below.
\begingroup\small\raggedright
\par\medskip\noindent\textbf{Baseline (720 records).} 7, 9, 26, 29, 32, 50, 59, 77, 83, 94, 98, 109, 114, 125, 128, 147, 152, 159, 195, 199, 204, 208, 213, 218, 233, 259, 268, 277, 287, 291, 299, 322, 329, 332, 338, 360--361, 368, 402, 405, 460, 464--465, 499, 509, 552, 591--592, 596, 618, 702, 732, 743, 748, 759, 773, 801, 811, 831, 857, 897, 901, 912, 915, 925, 932, 939, 942, 950, 954, 958, 978--979, 991, 994, 1004, 1012, 1022, 1027--1028, 1036, 1039, 1044, 1059, 1069, 1080, 1091, 1098--1099, 1123, 1138, 1151, 1182, 1209, 1215, 1219--1221, 1238, 1245, 1267--1268, 1302, 1309, 1331, 1336, 1351, 1366--1368, 1395, 1398, 1419, 1429, 1449, 1453--1454, 1459, 1487, 1500, 1531, 1577--1580, 1597, 1619--1620, 1640, 1642, 1647, 1661, 1666, 1683, 1688, 1708, 1732, 1754, 1758--1759, 1775, 1808--1809, 1812, 1829, 1858, 1872, 1875, 1921, 1974, 1984, 2013, 2016, 2026, 2031--2032, 2063, 2088, 2106, 2126, 2135, 2141, 2169, 2178--2179, 2224--2225, 2234, 2261, 2267, 2275, 2281, 2318, 2346, 2373, 2386, 2443, 2486, 2610, 2616, 2640, 2660, 2662--2665, 2721, 2775, 2859, 2899, 2910, 2912, 2997, 3004, 3035, 3084, 3102, 3105--3106, 3150, 3213, 3224, 3245, 3263, 3266, 3346, 3354, 3389, 3405, 3416, 3420, 3492, 3508, 3523, 3530, 3549, 3568, 3578, 3621, 3638, 3647, 3664, 3669, 3703--3704, 3722, 3741, 3755, 3763--3764, 3766, 3768, 3788, 3829, 3834, 3836, 3856, 3859, 3884, 3894, 3926--3927, 3931--3932, 3981, 4021, 4024, 4042, 4045, 4117--4120, 4149, 4158, 4171, 4186, 4259, 4274, 4277, 4282, 4290--4292, 4322, 4326, 4330, 4375, 4393--4394, 4418, 4423--4424, 4438, 4442, 4449--4450, 4454, 4456, 4471, 4495--4496, 4508, 4512--4513, 4530--4531, 4542, 4545, 4562, 4573, 4594, 4602, 4617, 4637, 4654, 4682, 4685--4686, 4704, 4740, 4742--4743, 4776, 4779, 4786, 4800, 4809, 4820, 4826, 4848, 4872--4873, 4879, 4886, 4896, 4899, 4907, 4931, 4942, 4947, 4955, 4960, 4973--4977, 4995, 4997, 4999, 5006, 5018, 5024, 5043, 5064, 5075--5076, 5126, 5136--5138, 5169--5170, 5175, 5188, 5191, 5194--5195, 5201, 5227--5228, 5236, 5267, 5275, 5277--5278, 5292--5293, 5310, 5318, 5323, 5331, 5356, 5392--5393, 5417, 5420, 5431--5432, 5445, 5461, 5475, 5478, 5485, 5487, 5516, 5522, 5548, 5556, 5570, 5586--5589, 5591, 5596, 5608, 5616, 5624, 5676, 5682, 5701--5702, 5706, 5727, 5739, 5776, 5794, 5799--5802, 5806, 5832, 5837, 5860, 5880, 5896--5897, 5917, 5922, 5939, 5947, 5949, 5954, 5956, 5964, 5970, 5972, 5999, 6007, 6015, 6050, 6067, 6084, 6091, 6097, 6179, 6186, 6193, 6215, 6219, 6233, 6235, 6291, 6302, 6309, 6325, 6327, 6333, 6352, 6357, 6372--6374, 6400, 6405, 6420, 6443, 6465, 6479, 6481, 6487, 6523, 6552, 6577, 6580, 6609, 6628--6629, 6649, 6697, 6745, 6755, 6757, 6759, 6817, 6821, 6828, 6830, 6835, 6843, 6862, 6868, 6882, 6896, 6900, 6905, 6934, 6941, 6997, 7000--7001, 7009, 7025, 7029, 7037, 7041, 7049, 7060, 7067, 7083, 7092, 7100, 7111, 7139--7140, 7144, 7157, 7165, 7196--7197, 7200--7201, 7219, 7287, 7302, 7307, 7325, 7328, 7378, 7406--7407, 7417, 7419, 7489, 7512, 7514, 7517--7518, 7531, 7543, 7547, 7558, 7562, 7587, 7602--7603, 7618--7619, 7643, 7651, 7654, 7676--7677, 7698--7699, 7707, 7761, 7780, 7882, 7895, 7934, 7999, 8020, 8023--8024, 8034--8035, 8054, 8056, 8079, 8121--8122, 8148, 8162, 8179, 8186--8188, 8242, 8319, 8372, 8472, 8503, 8509, 8520, 8532--8534, 8577, 8587, 8629, 8641--8644, 8673, 8694, 8696, 8702, 8724--8727, 8735, 8773, 8778--8781, 8860--8861, 8870, 8875, 8926, 8944--8945, 9025, 9056, 9079, 9108, 9127--9131, 9136, 9145--9146, 9169--9170, 9175, 9197--9200, 9211--9212, 9218, 9234, 9238, 9255, 9271--9273, 9285--9290, 9304--9305, 9316--9317, 9328, 9363, 9366, 9382, 9415, 9424--9425, 9427, 9440, 9468, 9472, 9490, 9505, 9534--9535, 9555--9558, 9585--9586, 9713--9716, 9771, 9810, 9812, 9817, 9838--9840, 9848--9849, 9876, 9940, 9960--9963, 10003, 10017--10018, 10035, 10063, 10093, 10100--10103, 10119, 10132, 10145--10148, 10191, 10227--10228, 10248--10249, 10251, 10264, 10324, 10331, 10335, 10393, 10505, 10520, 10633, 10683, 10743, 10818, 10848, 10854, 10980, 11070, 11195--11196, 11261, 11412, 11428, 11476.
\par\medskip\noindent\textbf{First addition (5).} 670, 5285, 8200, 8929, 10382.
\par\medskip\noindent\textbf{Further addition (5).} 651, 2568, 5519, 5780, 8300.
\par\medskip\noindent\textbf{Rank two at seven (12, already in the baseline).} 59, 147, 618, 2169, 4282, 4471, 5727, 5832, 6843, 8944, 9382, 9810.
\par\endgroup

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}